\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,bm}
\usepackage{microtype}
\DeclareMicrotypeSet*[expansion]{articletext}{encoding={T1,TS1}}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\ifdefined\newcounteralias
  \newtheorem{proposition}[theorem]{Proposition}
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{corollary}[theorem]{Corollary}
\else
  \usepackage{aliascnt}
  \newaliascnt{proposition}{theorem}
  \newtheorem{proposition}[proposition]{Proposition}
  \aliascntresetthe{proposition}
  \newaliascnt{lemma}{theorem}
  \newtheorem{lemma}[lemma]{Lemma}
  \aliascntresetthe{lemma}
  \newaliascnt{corollary}{theorem}
  \newtheorem{corollary}[corollary]{Corollary}
  \aliascntresetthe{corollary}
\fi
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\R/\Z}
\newcommand{\A}{\mathcal{A}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\act}{\mathfrak{a}}
\newcommand{\cEH}{c^{\mathrm{EH}}}
\newcommand{\FR}{\operatorname{ind}_{\mathrm{FR}}}
\newcommand{\EH}{\operatorname{ind}_{\mathrm{EH}}}
\newcommand{\FRrho}{\operatorname{ind}_{\Z_2}}
\newcommand{\EHrho}{\operatorname{ind}_{\mathrm{EH},\rho}}
\newcommand{\Erho}{E_\rho}
\newcommand{\Srho}{S_\rho^+}
\newcommand{\Gammarho}{\Gamma_\rho}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Fix}{Fix}

\definecolor{citationgreen}{rgb}{0,0.4,0}
\usepackage[bookmarks=true]{hyperref}
\hypersetup{
  bookmarksnumbered=true,
  bookmarksdepth=2,
  colorlinks=true,
  linkcolor=blue,
  citecolor=citationgreen,
  urlcolor=blue,
  filecolor=blue,
  linktoc=page,
  pdfstartview=Fit,
  pdftitle={Ekeland--Hofer capacities and convex duality for periodic and brake orbits}
}

\title[Ekeland--Hofer capacities and convex duality]
{Ekeland--Hofer capacities and convex duality\\
for periodic and brake orbits}
\date{}

\begin{document}

\begin{abstract}
We prove directly that the rational Ekeland--Hofer capacities of
a convex body agree with the spectral invariants of Clarke's dual
action. The comparison uses convexity in the nonpositive Fourier
modes and a linking argument that allows fixed vectors. For a
linear anti-symplectic involution preserving the body, the same
comparison holds on brake loops with the mod-two cohomological
index of half-period translation. The resulting selectors are
full actions of generalized brake closed characteristics. In
dimension $2n$, every selector with $k>n$ equals twice the least
brake action. Balls show that the cutoff is sharp.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

The Ekeland--Hofer minimax deforms the unit sphere in the positive
Fourier modes of $H^{1/2}$ loops. Clarke's dual action is defined
on mean-zero $L^2$ velocities, whose primitives lie in $H^1$.
For a convex body, why do these two minimax problems give the
same values? How does the comparison change when an anti-symplectic
involution prescribes time reversal?

Fix $n\geqslant1$ and write $\N=\{1,2,\ldots\}$. On
$\R^{2n}=\C^n$ we use the Euclidean scalar product, $J_0=i$ and
\[
 \omega_0(v,w)=\ip{J_0v}{w},\qquad
 \lambda_0(z)[v]=\frac{1}{2}\ip{J_0z}{v},\qquad
 \dot{x}=J_0\nabla H(x).
\]
A convex body $C$ is a compact convex set with nonempty interior.
It is centered if $0\in\interior C$ and smooth if $\partial C$ is $C^\infty$.
Positive curvature means that its second fundamental form is positive definite.

Write $B^{2n}(R)$ for the closed ball of radius $R$ about zero.
For a centered body $C$ define
\begin{equation}\label{eq:gauge}
 \begin{aligned}
 j_C(z)&=\inf\{r>0:z\in rC\},\qquad h_C=j_C^2,\\
 h_C^*(p)&=\sup_{z\in\R^{2n}}\bigl(\ip{p}{z}-h_C(z)\bigr).
 \end{aligned}
\end{equation}
The squared gauge $h_C$ and its Fenchel dual $h_C^*$ are convex
and positively homogeneous of degree two. On $S^1=\T$ write
$L^p=L^p(S^1,\R^{2n})$ and $H^s=H^s(S^1,\R^{2n})$, with subscript
$0$ for mean zero. Unless indicated otherwise we use the norm
topologies. The mean-zero primitive $\Pi:L^2_0\to H^1_0$ satisfies
\begin{equation}\label{eq:primitive}
 \frac{d}{dt}\Pi u=u,\qquad \int_0^1\Pi u(t)\,dt=0.
\end{equation}
For $u\in L^2_0$, the action of $\Pi u$ and the dual energy are
\begin{equation}\label{eq:velocity-functionals}
 \A(u)=\frac{1}{2}\int_0^1\ip{J_0\Pi u}{u}\,dt,\qquad
 \HH_C(u)=\int_0^1h_C^*(-J_0u)\,dt.
\end{equation}
On $\{\A>0\}$ their quotient is invariant under positive rescaling.
We take its sublevels on the unit sphere,
\begin{equation}\label{eq:quotient}
 \Psi_C(u)=\frac{\HH_C(u)}{\A(u)},\qquad
 \Lambda=\{u\in L^2_0:\|u\|_2=1,\ \A(u)>0\}.
\end{equation}
Time translation $(\theta\cdot u)(t)=u(t+\theta)$ commutes with
$\Pi$ by \eqref{eq:primitive} and preserves both functionals in
\eqref{eq:velocity-functionals}. Write $\FR$ for the rational
Fadell--Rabinowitz index \eqref{eq:FR}. Following \cite[\S2.2]{BBLM23},
we define the spectral invariants of Clarke's dual action by
\begin{equation}\label{eq:selector}
 s_k(C)=\inf\{a>0:\FR\{u\in\Lambda:\Psi_C(u)<a\}\geqslant k\},
 \qquad k\in\N.
\end{equation}
The Ekeland--Hofer minimax \eqref{eq:EH-body} defines $\cEH_k(C)$
for every convex body.

\begin{mainthm}\label{thm:main}
For every convex body $C\subset\R^{2n}$, $p\in\interior C$, and $k\geqslant1$,
\begin{equation}\label{eq:main}
 s_k(C-p)=\cEH_k(C).
\end{equation}
In particular the common value $s_k(C):=s_k(C-p)$ is independent of $p$.
\end{mainthm}

For smooth positively curved bodies the upper bound
$\cEH_k(C)\leqslant s_k(C)$ follows from \cite[(3.3) and
Proposition~3.1]{BBLM23}. In the remark following
\cite[Theorem~A]{Mat25}, Matijevi\'c records \eqref{eq:main}
using the comparison with equivariant symplectic homology by
Gutt and Ramos \cite[Theorem~1.2]{GR24}.

We work with the deformation group of Ekeland and Hofer
\cite[p.~556]{EH90}. For the upper bound we add the nonpositive
modes to the positive rays through primitives of velocities in a
dual sublevel. The resulting set links every deformed sphere.
For the reverse inequality we first take $C$ centered, smooth and
positively curved. Maximizing the action functional of $\tau h_C$
in the nonpositive modes gives a function on the positive modes.
By Fenchel duality its negative sublevel on the unit sphere has the
same index as $\{\Psi_C<\tau\}$. We use the maximizers to deform
the sphere (Section~\ref{sec:homogeneous-graph}).

Fix $0<c<s_k(C)$ outside the characteristic spectrum and an
admissible Hamiltonian $H$. We construct a path of admissible
Hamiltonians from $H_0$ to $H_1\geqslant H$. The deformation gives
$\cEH_k(H_0)>c$. Along the path the quadratic part at infinity
is fixed and $c$ remains noncritical. The minimax value varies
continuously through critical values, so
$\cEH_k(H)\geqslant\cEH_k(H_1)>c$. Convex approximation removes
the boundary assumptions (Section~\ref{sec:comparison}).

Let $\rho$ be a linear anti-symplectic involution of $\R^{2n}$,
so $\rho^2=\id$ and $\rho^*\omega_0=-\omega_0$. Suppose $\rho C=C$.
A brake loop $x\in H^1$ and its velocity $u=\dot{x}$ satisfy
\[
 x(-t)=\rho x(t),\qquad u(-t)=-\rho u(t).
\]
Among time translations only the identity and the half-period shift
$(\sigma x)(t)=x(t+1/2)$ preserve the space of brake loops.
We use the cohomological index of this $\Z_2$-action over $\F$.
In the adapted coordinates of Section~\ref{r:sec:rc-dual}, we
restrict the dual minimax to brake velocities in $L^2$ and the
Hamiltonian minimax to brake loops in $H^{1/2}$. This gives
$s_k(C,\rho)$ for centered $C$ and $\cEH_k(C,\rho)$ for arbitrary
$C$, as in \eqref{r:eq:selector} and \eqref{r:eq:eh-definition}.

\begin{mainthm}\label{r:thm:main}
For every $\rho$-invariant convex body $C$, every
$p\in\Fix(\rho)\cap\interior C$, and every $k\geqslant1$,
\begin{equation}\label{r:eq:main}
 s_k(C-p,\rho)=\cEH_k(C,\rho).
\end{equation}
The values are positive, finite, and independent of the fixed interior
center and adapted coordinates. They are monotone under inclusions,
homogeneous of degree two, and satisfy
\[
 \cEH_k(SC,S\rho S^{-1})=\cEH_k(C,\rho)
 \quad\text{for every linear symplectic map }S.
\]
\end{mainthm}

Write $s_k(C,\rho)$ for the common value in \eqref{r:eq:main}.
For higher real capacities Shi and Lu use the genus of closed
invariant sets, defined by equivariant maps to punctured sign
representations \cite[\S7]{SL22}. We make no identification
between the genus and the cohomological index.

A generalized brake closed characteristic is a nonconstant
absolutely continuous loop $y:S^1\to\partial C$ such that
\begin{equation}\label{r:eq:brake-characteristic}
 y(-t)=\rho y(t),\qquad
 \omega_0(z-y(t),\dot{y}(t))\leqslant0\quad(z\in C)
\end{equation}
almost everywhere. We allow iterates and intervals of rest.
Jin and Lu identify the first real capacity with the least full
action of such a loop \cite[Theorems~1.3, 1.11 and Remark~1.12]{JL20}.

For centered $C$, let $u$ minimize $\Psi_C$ on the brake velocities
in $\Lambda$. Then $t\mapsto u(2t)$ is fixed by $\sigma$ and has
quotient $2s_1(C,\rho)$. Thus the closed sublevel at this value
has infinite index. To study the strict sublevel, cut the primitive
of a brake velocity at $-1/4$ and $1/4$. If the endpoints coincide,
the two arcs close up to give brake loops. Traversing each in time
one preserves their total action and halves their total dual energy.
The endpoints must therefore be distinct below $2s_1(C,\rho)$.
Their difference changes sign under $\sigma$, so its normalization
bounds the index by $\dim\ker(I+\rho)=n$ (Section~\ref{r:sec:bounds}).

For $0<a_1\leqslant\cdots\leqslant a_n$, write
$\bm{a}=(a_1,\ldots,a_n)$ and set
\begin{equation}\label{eq:ellipsoid-definition}
 E(\bm{a})=\left\{z\in\C^n:
       \sum_{j=1}^n\frac{\pi|z_j|^2}{a_j}\leqslant1\right\},
 \qquad \rho_0(q,p)=(q,-p).
\end{equation}

\begin{mainthm}\label{r:thm:plateau}
Let $C$ be a $\rho$-invariant convex body in $\R^{2n}$.
Each $s_k(C,\rho)$ is the full action $\int_y\lambda_0$ of a
generalized brake closed characteristic $y$ on $\partial C$.
For every $z_0\in\Fix(\rho)\cap\interior C$, the loop $y-z_0$
admits the parametrization \eqref{r:eq:rc-generalized-brake} in
adapted coordinates, with $h=h_{C-z_0}$ and $T=s_k(C,\rho)$.
This parametrization is classical if $\partial C$ is smooth.
The least brake action is $\beta_\rho(C)=s_1(C,\rho)$, and
\begin{equation}\label{r:eq:plateau-bounds}
 \begin{aligned}
 \beta_\rho(C)\leqslant s_k(C,\rho)&\leqslant 2\beta_\rho(C) &&(k\geqslant1),\\
 s_k(C,\rho)&=2\beta_\rho(C) &&(k>n).
 \end{aligned}
\end{equation}
The cutoff $n$ is sharp. On the diagonal ellipsoid,
\begin{equation}\label{r:eq:ellipsoid-intro}
 s_k(E(\bm{a}),\rho_0)=
 \begin{cases}
 \min\{a_k,2a_1\},&1\leqslant k\leqslant n,\\
 2a_1,&k>n.
 \end{cases}
\end{equation}
\end{mainthm}

\section{The Ekeland--Hofer minimax}\label{sec:indices}

\subsection{The circle index and the action functional}

For a compact Lie group $G$ and a metrizable $G$-space $X$ we use
singular cohomology of the Borel construction
\[
 X_G=(EG\times X)/G,\qquad
 p_X:X_G\longrightarrow BG,\qquad [z,x]\longmapsto[z].
\]
Here $EG\to BG$ is a universal principal bundle, and the quotient
uses the diagonal action. We use the same convention for pairs.
For $G=S^1$ take $ES^1=S(\ell^2(\C))$ with scalar multiplication.
The first Chern class $e$ of the weight-one line generates
$H^*(BS^1;\Q)=\Q[e]$, with $|e|=2$. The rational Fadell--Rabinowitz
index \cite[\S7]{FR78} is
\begin{equation}\label{eq:FR}
 \FR(X)=\sup\{j\in\N:p_X^*(e^{j-1})\ne0\},\qquad
 \FR(\varnothing)=0.
\end{equation}
Every equivariant map $f:X\to Y$ induces a map $f_G:X_G\to Y_G$
with $p_Y\circ f_G=p_X$. Thus $\FR(X)\leqslant\FR(Y)$ for $G=S^1$.

\begin{lemma}\label{lem:weighted-index}
If $V=\bigoplus_{j=1}^d\C_{(m_j)}$, where
$\theta\cdot z=e^{2\pi i m_j\theta}z$ and $m_j\in\Z\setminus\{0\}$,
then its unit sphere satisfies $\FR(S(V))=d$.
\end{lemma}
\begin{proof}
The weight-$m$ line has first Chern class $me$, by tensor powers
and duality. For $d>0$ the Gysin sequence of the associated sphere
bundle gives
\[
 \ker p_{S(V)}^*=\bigl((m_1\cdots m_d)e^d\bigr)=(e^d)
 \quad\text{in }\Q[e].
\]
For $d=0$ the sphere is empty.
\end{proof}

We use the real Hilbert space $E$ with Fourier decomposition and norm
\begin{equation}\label{eq:E}
 \begin{aligned}
 E&=H^{1/2}(\T,\C^n)=E^-\oplus E^0\oplus E^+,\\
 x(t)&=\sum_{m\in\Z}e^{2\pi imt}x_m,\\
 \|x\|_E^2&=|x_0|^2+2\pi\sum_{m\ne0}|m||x_m|^2.
 \end{aligned}
\end{equation}
The summands consist of the negative, constant and positive modes.
We write $P^-,P^0,P^+$ for the projections on $E$ or $L^2$,
and $x^\pm=P^\pm x$, $x^0=P^0x$.
By Sobolev embedding,
\[
 i:E\hookrightarrow L^2\ \text{is compact},\qquad
 \|x\|_p\leqslant C_p\|x\|_E\quad(1\leqslant p<\infty).
\]
Write $i^*:L^2\to E$ for the adjoint. The primitive
$\Pi:L^2_0\to H^1_0$ is bounded, hence compact into $E$.
The symplectic action extends to $E$ by
\begin{equation}\label{eq:free-action}
 \act(x)=\pi\sum_{m\in\Z}m|x_m|^2
 =\frac{1}{2}\bigl(\|x^+\|_E^2-\|x^-\|_E^2\bigr).
\end{equation}
For $x\in H^1$ and $y\in E$, Parseval's identity gives
\begin{equation}\label{eq:mixed-pairing}
 \ip{-J_0\dot{x}}{y}_{L^2}
 =\ip{x^+}{y^+}_E-\ip{x^-}{y^-}_E.
\end{equation}
In particular $\act(x)=\int_x\lambda_0$ and
$\A(u)=\act(\Pi u)$.

\subsection{Deformations and strict sublevels}

Let $S^+=\{x\in E^+:\|x\|_E=1\}$. The group $\Gamma$ of
\cite[p.~556]{EH90} consists of the equivariant homeomorphisms
$\Theta:E\to E$ of the form
\begin{equation}\label{eq:deformation}
 \Theta(x)=e^{\theta_+(x)}x^++x^0+e^{\theta_-(x)}x^-+K(x),
\end{equation}
where $\theta_\pm$ are continuous and invariant, $K$ is continuous
and equivariant, and all three vanish for $\act(x)\leqslant0$ or
$\|x\|_E\geqslant R$ for some $R$. On bounded sets the exponents
are bounded and $K$ has relatively compact image. Requiring
vanishing only for $\act(x)<0$ or $\|x\|_E>R$ gives the same
group by continuity, since $\{\act<0\}$ is dense in $\{\act\leqslant0\}$.
Both $\Theta$ and its inverse preserve bounded sets. Solving
\eqref{eq:deformation} for $x$ gives exponents
$-\theta_\pm\circ\Theta^{-1}$ and a compact correction obtained by
rescaling the components of $-K\circ\Theta^{-1}$. The same compactness
holds under composition since bounded scalar multiples of relatively
compact sets are relatively compact.

For invariant $V\subset E$ use the neighborhood definition of
\cite[\S3.1 and Remark~A.1]{BBLM23},
\begin{equation}\label{eq:pseudoindex}
 \EH(V)=\inf_{\Theta\in\Gamma}
 \inf_{\substack{U\supset V\cap\Theta(S^+)\\U\text{ open, invariant in }E}}
 \FR(U).
\end{equation}
For open $V$, this reduces to
\begin{equation}\label{eq:open-index}
 \EH(V)=\inf_{\Theta\in\Gamma}\FR(\Theta^{-1}(V)\cap S^+).
\end{equation}
For $Y=\Theta^{-1}(V)\cap S^+$ we have an equivariant retraction
\[
 \{x:x^+\ne0,\ x^+/\|x^+\|_E\in Y\}
 \longrightarrow Y,\qquad x\longmapsto x^+/\|x^+\|_E.
\]
Its domain is open. Applying $\Theta$ to it gives a neighborhood
of $V\cap\Theta(S^+)$ of index $\FR(Y)$. Every such neighborhood
has index at least $\FR(Y)$.

Let $\mathcal{F}(C)$ consist of smooth $H:\R^{2n}\to[0,\infty)$
vanishing near $C$ and equal to $b|z|^2$ outside a compact set,
where the outer slope $b$ satisfies $b>\pi$ and $b\notin\pi\N$. Define
\begin{equation}\label{eq:Phi}
 \Phi_H(x)=\act(x)-\int_0^1H(x(t))\,dt.
\end{equation}
The minimax values of $H$ and $C$ are
\begin{equation}\label{eq:EH-body}
 \begin{aligned}
 \cEH_k(H)&=\inf\{a\in\R:\EH\{\Phi_H<a\}\geqslant k\},
 \\
 \cEH_k(C)&=\inf_{H\in\mathcal{F}(C)}\cEH_k(H).
 \end{aligned}
\end{equation}
We take $\inf\varnothing=+\infty$. A set $V$ with
$\sup_V\Phi_H<a$ lies in $\{\Phi_H<a\}$, and each strict sublevel
has supremum at most its defining level. Hence
\begin{equation}\label{eq:minimax}
 \cEH_k(H)=\inf_{\EH(V)\geqslant k}\;\sup_{x\in V}\Phi_H(x).
\end{equation}

Ekeland and Hofer use the Alexander--Spanier index of
$\Theta(V)\cap S^+$, minimized over $\Theta\in\Gamma$
\cite[pp.~556--558]{EH90}. By \eqref{eq:minimax}, inversion in
$\Gamma$ and \eqref{eq:open-index}, it suffices to compare the
indices on relatively open invariant $Y\subset S^+$. First compare
the two models of the Borel construction in Alexander--Spanier
cohomology. In one direction take the inclusion of the finite-support
sphere $S^\infty$ of \cite{EH90} into $ES^1$. In the other, send
$z\in ES^1$ to the normalization of
\[
 \bigl(z_j\max\{|z_j|-\|z\|_\infty/2,0\}\bigr)_{j\geqslant1}.
\]
This vector is nonzero and its support is locally contained in a
common finite set, so the map is continuous for the direct limit
topology. Both maps are equivariant and pull back the associated
weight-one line to its counterpart. Thus on the two diagonal
quotients exactly the same powers of the Chern class are nonzero.

In our model $Y_{S^1}$ is locally a product over Hilbert projective
space. The base and total space are metrizable and locally
contractible, so singular and Alexander--Spanier cohomology agree
naturally over $\Q$ \cite[\S4, Theorem~4.8 and the comparison
following it]{Bar06}. This identifies \eqref{eq:EH-body} with
\cite[(9)--(10), (13)--(14)]{EH90}.

\subsection{Linking by a Thom class}\label{sec:linking}

Half-period translation on brake loops fixes all even Fourier
modes. To use the same linking argument for both actions we take
a relative Thom class in all the nonpositive modes of each finite
truncation, including the fixed directions.

\begin{lemma}\label{lem:compact-detection}
Let $X$ be a metrizable $G$-space and $\Bbbk$ a field. If
$\xi\in H^*(BG;\Bbbk)$ has $p_X^*\xi\ne0$, some compact invariant
$K\subset X$ satisfies $p_K^*\xi\ne0$.
\end{lemma}
\begin{proof}
Over a field the nonzero class pairs nontrivially with a finite
singular cycle. Its support in $X_G$ is compact, and so is the
inverse image of this support in $EG\times X$, since the quotient
by a compact group is closed with compact fibers. Project that
inverse image to $X$. The resulting compact invariant set $K$
supports the same cycle in $K_G$ with the same pairing.
\end{proof}

For the next lemma $E$ may also be a closed real subspace
preserved by the Fourier projections, with $E^\pm,E^0$ and $S^+$
restricted accordingly. Let $G$ act orthogonally, preserving
each mode, and impose all the conditions of \eqref{eq:deformation}
on $\Theta$ with $G$ in place of $S^1$. Denote the sum of modes
$-N,\ldots,0$ by $D_N$ and the orthogonal projection by $P_{D_N}$.
Assume each $D_N$ is equivariantly oriented over $\Bbbk$.
This holds over $\F$, and for $S^1$ over $\Q$ by connectedness.

\begin{lemma}\label{lem:linking}
Let $V\subset\{\act>0\}$ be compact and invariant. Put
\[
 \mathcal{W}=\{rv:r>0,\ v\in V\}.
\]
If $O\subset E$ is invariant and open, with
\[
 O\supset\Theta(E^-+E^0+\mathcal{W})\cap S^+,
\]
then, for $\xi\in H^*(BG;\Bbbk)$,
\[
 p_{\mathcal{W}}^*\xi\ne0\quad\Longrightarrow\quad p_O^*\xi\ne0.
\]
\end{lemma}
\begin{proof}
Suppose $p_{\mathcal{W}}^*\xi\ne0$. Since $\act(v)>0$ implies
$v^+\ne0$, the set
\[
 K=\{v^+/\|v^+\|_E:v\in V\}\subset S^+
\]
is compact. Normalized positive projection maps $\mathcal{W}$
equivariantly to $K$, so $p_K^*\xi\ne0$. Moreover
\[
 E^-+E^0+\mathcal{W}
 =\{z+rv:z\in E^-\oplus E^0,\ v\in K,\ r>0\}.
\]

Choose $R>1$ beyond the cutoff of $\Theta$. In $D_N\oplus\R$ take
the closed half ball
\[
 B_N=\{(z,r):\|z\|_E^2+r^2\leqslant R^2,\ r\geqslant0\},
\]
with trivial action on $\R$. To impose the sphere and mode
conditions simultaneously, define
\begin{equation}\label{eq:linking-map}
 \begin{aligned}
 F_N:K\times B_N&\longrightarrow D_N\oplus\R,\\
 (v,z,r)&\longmapsto
 \bigl(P_{D_N}\Theta(z+rv),\ \|\Theta(z+rv)\|_E^2-1\bigr).
 \end{aligned}
\end{equation}
On $K\times\partial B_N$ either $r=0$ or $\|z+rv\|_E=R$.
In both cases $\Theta$ fixes $z+rv$, so the boundary value is
$(z,\|z\|_E^2+r^2-1)$ and never vanishes.

For all sufficiently large $N$ we have
\begin{equation}\label{eq:linking-zeros}
 F_N(v,z,r)=0\quad\Longrightarrow\quad \Theta(z+rv)\in O.
\end{equation}
Otherwise take zeros along $N\to\infty$ with
$x_N=z_N+r_Nv_N$ and $\Theta(x_N)\notin O$.
Writing $K_\Theta$ for the compact term in \eqref{eq:deformation},
the first component of \eqref{eq:linking-map} gives
\[
 z_N=-e^{-\theta_-(x_N)}P_{D_N}P^-K_\Theta(x_N)-P^0K_\Theta(x_N).
\]
Since $(x_N)$ is bounded and $K_\Theta$ is compact on bounded sets,
the convergence $P_{D_N}\to P^-+P^0$ uniformly on compact sets
makes $(z_N)$ precompact.

Along a subsequence
$x_N\to z+rv$ with $v\in K$, $r\geqslant0$ and $z\in E^-\oplus E^0$.
The two equations in \eqref{eq:linking-map} now give
$\Theta(z+rv)\in S^+\setminus O$. If $r=0$, then $\Theta(z)=z$
cannot lie in $S^+$. If $r>0$, the defining inclusion for $O$
gives a contradiction.

Fix such an $N$ and put $X=K\times B_N$, $A=K\times\partial B_N$.
Projection induces a bundle $\pi:X_G\to K_G$ with fiber $B_N$.
Set $d=\dim D_N+1$. The equivariant map $F_N$ pulls the Thom class
of $D_N\oplus\R$ over $BG$ back to a class in
\[
 H^d\bigl(X_G,(X\setminus F_N^{-1}(0))_G;\Bbbk\bigr).
\]
Its image $U$ in $H^d(X_G,A_G;\Bbbk)$ is a Thom class for $\pi$.
Indeed, on $A$ the straight-line homotopy to $(z,r-1)$ avoids
zero. When $z=0$ there, $r=0$ or $R$, so $r^2-1$ and $r-1$ have
the same strict sign. Translation by $-(0,1)$ has degree one on
each fiber, and radial rescaling about $(0,1)$ identifies the half
ball and its boundary equivariantly with a disk and its sphere.

The Thom isomorphism
\cite[Corollary~4D.9 and Theorem~4D.10]{Hat02} gives
\[
 \pi^*p_K^*\xi\smile U\ne0\qquad\text{in }H^{*+d}(X_G,A_G;\Bbbk).
\]
Suppose $p_O^*\xi=0$. Let $P=\{(v,z,r)\in X:\Theta(z+rv)\in O\}$.
The equivariant map $(v,z,r)\mapsto\Theta(z+rv)$ from $P$ to $O$
shows that $\pi^*p_K^*\xi$ vanishes on $P_G$. Thus the first factor
lifts relative to $P_G$. By construction
$U$ lifts relative to $(X\setminus F_N^{-1}(0))_G$.
These two open sets cover $X_G$ by \eqref{eq:linking-zeros}.
The relative cup product of the lifts thus takes values in
$H^{*+d}(X_G,X_G;\Bbbk)=0$ \cite[\S3.2]{Hat02}.
Its image in $H^{*+d}(X_G,A_G;\Bbbk)$ is $\pi^*p_K^*\xi\smile U$,
a contradiction.
\end{proof}

Apply Lemma~\ref{lem:linking} to $\Theta^{-1}$, the inverse image
of a neighborhood in \eqref{eq:pseudoindex} and $\xi=e^{j-1}$.
Taking the infima gives
\begin{equation}\label{eq:compact-linking}
 \EH(E^-+E^0+\mathcal{W})\geqslant\FR(\mathcal{W}).
\end{equation}
Compare the linear case in \cite[Proposition~1]{EH90} and the
cones of primitives in \cite[Lemma~3.6]{BBLM23}.

\subsection{Minimax properties}

For $N\geqslant1$ let $V_N\subset E^+$ be the sum of the first
$N$ positive Fourier modes.

\begin{proposition}\label{prop:eh-facts}
The capacities satisfy
\begin{equation}\label{eq:EH-properties}
 \begin{gathered}
 C\subset D\ \Longrightarrow\ \cEH_k(C)\leqslant\cEH_k(D),\\
 \cEH_k(rC+p)=r^2\cEH_k(C)\qquad(r>0,\ p\in\R^{2n}).
 \end{gathered}
\end{equation}
For $H\in\mathcal{F}(C)$ with outer slope $b$, all $\cEH_k(H)$
are positive. They are finite precisely for $k\leqslant n\lfloor b/\pi\rfloor$.
Each finite value is a critical value of $\Phi_H$.
For admissible $H,G$,
\[
 H\leqslant G\quad\Longrightarrow\quad\cEH_k(H)\geqslant\cEH_k(G).
\]
If their difference is bounded and their selectors are finite, then
\begin{equation}\label{eq:eh-bounded-perturbation}
 |\cEH_k(H)-\cEH_k(G)|\leqslant\|H-G\|_\infty.
\end{equation}
\end{proposition}
\begin{proof}
Sublevel inclusions give monotonicity in $H$ and
\eqref{eq:eh-bounded-perturbation}. Inclusion of the Hamiltonian
classes gives monotonicity in $C$.

Let $P(x)=ax+p$ with $a>0$ and $p\in E^0$. For $v\in S^+$ the
path $\gamma(t)=a^t v+tp$, $0\leqslant t\leqslant1$, has action
$a^{2t}/2$ and squared norm $a^{2t}+t^2|p|^2$. It solves
\begin{equation}\label{eq:dilation}
 \dot{x}=\chi(\act(x))\zeta(\|x\|_E^2)\bigl((\log a)x^++p\bigr)
\end{equation}
for smooth $[0,1]$-valued cutoffs equal to one on the respective
ranges, with $\chi=0$ on $(-\infty,0]$ and $\zeta$ compactly
supported. The field is globally Lipschitz. If $I(x)$ is the
integral of the product of the cutoffs along the trajectory from
$x$ over $[0,1]$, the time-one map is
\[
 \delta_{a,p}(x)=a^{I(x)}x^++x^0+x^-+I(x)p.
\]
Thus $\delta_{a,p}\in\Gamma$ and $\delta_{a,p}=P$ on $S^+$.
Conjugation by $P$ preserves \eqref{eq:deformation} and the sign
of $\act$, so
\[
 P\Theta(S^+)=(P\Theta P^{-1})\delta_{a,p}(S^+)
\]
runs through all deformed spheres as $\Theta$ varies in $\Gamma$.
Hence $P$ preserves the pseudoindex.

For $H_a(z)=a^2H(z/a)$ we have $\Phi_{H_a}(ax)=a^2\Phi_H(x)$.
For translation, $\Phi_{H(\cdot-p)}(x+p)=\Phi_H(x)$, with quadratic
part now centered at $p$. Allowing the outer quadratic to be
$b|z-p|^2$ leaves the infimum in \eqref{eq:EH-body} unchanged. For any other center
$q$ and nonresonant $b'>b$, the function $b'|z-q|^2$ dominates
$b|z-p|^2$ outside a large ball. Interpolating by a radial cutoff
there gives an admissible majorant with the new center. Interchange
$p$ and $q$ and use Hamiltonian monotonicity to obtain equality.

Choose $p\in\interior C$ and $r>0$ with $H=0$ on $p+B^{2n}(r)$.
Quadratic growth gives $H(p+z)\leqslant K|z|^4/r^2$ for some $K>0$.
Hence for small $a>0$,
\[
 \inf_{p+aS^+}\Phi_H\geqslant a^2/2-KC_4^4a^4/r^2>0.
\]
The strict sublevel at this lower bound misses the deformed
sphere $p+aS^+$, so its pseudoindex is zero.

Let $N=\lfloor b/\pi\rfloor$ and $M=\sup_z\bigl|H(z)-b|z|^2\bigr|$.
We claim that for $a>M$,
\begin{equation}\label{eq:slope-index}
 \EH\{\Phi_H<a\}=\FR(S^+\cap V_N)=nN.
\end{equation}
Indeed, on $E^-\oplus E^0\oplus V_N$,
\[
 \Phi_H(x)\leqslant M+\sum_{m\leqslant N}(\pi m-b)|x_m|^2\leqslant M.
\]
Taking $V=S^+\cap V_N$ in \eqref{eq:compact-linking} gives the lower
bound. Conversely, for $v\in S^+\cap V_N^\perp$,
\[
 \Phi_H(rv)\geqslant\frac{r^2}{2}
 \left(1-\frac{b}{\pi(N+1)}\right)-M.
\]
For large $r$ this exceeds $a$. The slice in \eqref{eq:open-index}
for $\delta_{r,0}$ then maps to $S^+\cap V_N$ by normalized projection.
This proves \eqref{eq:slope-index} by Lemma~\ref{lem:weighted-index},
and hence the finiteness assertion.

For compactness put $L=P^+-P^-$ and $q(z)=\nabla H(z)-2bz$.
The Hessian of $H$ is bounded, so $\Phi_H$ has Lipschitz gradient
\begin{equation}\label{eq:gradient}
 \nabla\Phi_H(x)=Lx-i^*\nabla H(x)=(L-2bi^*i)x-i^*q(x).
\end{equation}
The last term has relatively compact image since $q$ is bounded.
The linear term has eigenvalues $-2b$ on constants and
$\operatorname{sign}(m)-b/(\pi|m|)$ on modes $m\ne0$. Their absolute
values are bounded away from zero by nonresonance. Thus every
sequence with gradient tending to zero has a convergent subsequence,
and the critical values form a closed set. At a critical point
the Fourier coefficients satisfy
$2\pi m x_m=(\nabla H(x))_m$ for all $m$. Since $\nabla H(x)\in L^2$,
we obtain $x\in H^1$ and $\dot{x}=J_0\nabla H(x)$, hence smoothness.

Fix a positive noncritical $c$ and a band
$[c-2\varepsilon,c+2\varepsilon]\subset(0,\infty)$ free of critical
values. Compactness bounds $\|\nabla\Phi_H\|_E$ below by $\eta>0$
on the band. Put $Y_\pm=\{\Phi_H<c\pm\varepsilon\}$. Choose a smooth
$[0,1]$-valued cutoff $\chi$ supported in the interior of the band
and equal to one on $[c-\varepsilon,c+\varepsilon]$.
Given $\Theta\in\Gamma$, take
\[
 R>\sup_{v\in S^+}\|\Theta(v)\|_E+3\varepsilon/\eta
\]
and a smooth compactly supported $[0,1]$-valued cutoff $\zeta$
equal to one on $[0,R^2]$. Consider the equivariant flow
$\varphi_t$ of
\begin{equation}\label{eq:ascent}
 \dot{x}=a_H(x)\nabla\Phi_H(x),\qquad
 a_H(x)=\frac{\chi(\Phi_H(x))\zeta(\|x\|_E^2)}
                   {\|\nabla\Phi_H(x)\|_E^2}.
\end{equation}
Extended by zero off the band, the field is locally Lipschitz
with speed at most $1/\eta$, so the flow is global.
With $\beta_t(x)=\int_0^t a_H(\varphi_s(x))\,ds$, variation of
constants in \eqref{eq:gradient} gives
\begin{align*}
 \varphi_t(x)&=e^{\beta_t(x)}x^++x^0+e^{-\beta_t(x)}x^-+K_t(x),\\
 K_t(x)&=-\int_0^t e^{(\beta_t(x)-\beta_s(x))L}
 a_H(\varphi_s(x))\, i^*\nabla H(\varphi_s(x))\,ds.
\end{align*}
For bounded initial data and times the trajectories stay bounded.
Since $i^*$ is compact and the factors on each summand are bounded,
the integrand has relatively compact range.
The closed convex hull of a compact set is compact, so the integral
is compact on bounded sets. Since $H\geqslant0$, the cutoffs fix
$\{\act\leqslant0\}$ and the complement of a ball. Thus
$g=\varphi_{3\varepsilon}\in\Gamma$.

Along trajectories from $\Theta(S^+)$ the norm cutoff is one
up to time $3\varepsilon$. The action $\Phi_H$ is nondecreasing
and has derivative one whenever $c-\varepsilon\leqslant\Phi_H
\leqslant c+\varepsilon$. It follows that
\[
 Y_+\cap g\Theta(S^+)\subset g\bigl(Y_-\cap\Theta(S^+)\bigr).
\]
Since $g\Theta\in\Gamma$, this gives
$\EH(Y_+)\leqslant\FR(Y_-\cap\Theta(S^+))$ for every $\Theta$.
Taking the infimum in \eqref{eq:open-index} and using
$Y_-\subset Y_+$ gives equality of the pseudoindices. Thus $c$
cannot be a minimax value.
\end{proof}

\section{The dual action on velocities}\label{sec:dual-action}

\subsection{The support function}

Let $B^{2n}(r)\subset C\subset B^{2n}(R)$ with $r>0$.
For $\sigma_C(p)=\max_{z\in C}\ip{p}{z}$, maximize first on
$j_C(z)=t$ in \eqref{eq:gauge} to obtain
\begin{equation}\label{eq:support}
 h_C^*(p)=\sup_{t\geqslant0}(t\sigma_C(p)-t^2)=\frac{1}{4}\sigma_C(p)^2.
\end{equation}
Thus $C\subset D$ implies $\HH_C\leqslant\HH_D$, and
$\HH_{\lambda C}=\lambda^2\HH_C$ for $\lambda>0$. The same relations
hold for the quotient \eqref{eq:quotient}, hence for the selectors
\eqref{eq:selector} by sublevel inclusion. Moreover,
\[
 \frac{r^2}{4}\|u\|_2^2\leqslant\HH_C(u)\leqslant\frac{R^2}{4}\|u\|_2^2.
\]
Since $\sigma_C$ is $R$-Lipschitz, Cauchy--Schwarz gives
\[
 |\HH_C(u)-\HH_C(v)|\leqslant
 \frac{R^2}{4}(\|u\|_2+\|v\|_2)\|u-v\|_2.
\]
In particular $\HH_C$ is continuous and $\Psi_C$ is continuous on
$\{\A>0\}$.

\subsection{Ellipsoids and bounds for the selectors}\label{sec:examples}

For $E(\bm{a})$ as in \eqref{eq:ellipsoid-definition}, denote by
$\mu_k(\bm{a})$ the $k$th entry of the multiset
$\{ma_j:m\in\N,\ 1\leqslant j\leqslant n\}$ in nondecreasing order.

\begin{lemma}\label{lem:quotient-finite}
For every $k\in\N$,
\begin{equation}\label{eq:ellipsoid}
 s_k(E(\bm{a}))=\mu_k(\bm{a}).
\end{equation}
In particular, if $B^{2n}(r)\subset C\subset B^{2n}(R)$ and $r>0$, then
\begin{equation}\label{eq:finite}
 \pi r^2\lceil k/n\rceil\leqslant s_k(C)
 \leqslant\pi R^2\lceil k/n\rceil.
\end{equation}
\end{lemma}
\begin{proof}
We have $h_{E(\bm{a})}^*(p)=\sum_{j=1}^n a_j|p_j|^2/(4\pi)$.
For $u_j(t)=\sum_{m\ne0}u_{jm}e^{2\pi imt}$, the identity
$(\Pi u)_m=u_m/(2\pi im)$ and \eqref{eq:free-action} give
\begin{equation}\label{eq:ellipsoid-Fourier}
 \begin{aligned}
 4\pi\HH_{E(\bm{a})}(u)&=\sum_{j=1}^n\;\sum_{m\ne0}a_j|u_{jm}|^2,\\
 4\pi\A(u)&=\sum_{j=1}^n\;\sum_{m\ne0}\frac{|u_{jm}|^2}{m}.
 \end{aligned}
\end{equation}
Thus for $b>0$,
\begin{equation}\label{eq:ellipsoid-quadratic}
 q_b(u):=4\pi\bigl(\HH_{E(\bm{a})}(u)-b\A(u)\bigr)
 =\sum_{j=1}^n\;\sum_{m\ne0}(a_j-b/m)|u_{jm}|^2.
\end{equation}
On the unit sphere $q_b<0$ implies $\A>0$, so it describes exactly
the strict sublevel $\{\Psi_{E(\bm{a})}<b\}$. Let $V$ be the complex
span of the coordinate modes $(j,m)$ with $m>0$ and $ma_j<b$.
For $u=v+w\in V\oplus V^\perp$ in this sublevel,
$q_b(v)<0\leqslant q_b(w)$. Consider the homotopy
\begin{equation}\label{eq:ellipsoid-retraction}
 u\longmapsto\frac{v+(1-t)w}{\|v+(1-t)w\|_2}\qquad(0\leqslant t\leqslant1).
\end{equation}
This is an equivariant deformation retraction onto the unit sphere of $V$,
since $q_b(v)+(1-t)^2q_b(w)\leqslant q_b(u)<0$.
Lemma~\ref{lem:weighted-index} gives
\[
 \FR\{\Psi_{E(\bm{a})}<b\}=\dim_\C V
 =\#\{(j,m):1\leqslant j\leqslant n,\ m\in\N,\ ma_j<b\}.
\]
Taking the threshold proves \eqref{eq:ellipsoid}, including
multiplicities. For a ball all $a_j=\pi R^2$, so
$s_k(B^{2n}(R))=\pi R^2\lceil k/n\rceil$. Monotonicity gives
\eqref{eq:finite}.
\end{proof}

\section{Convex reduction and the positive sphere}\label{sec:homogeneous-graph}

\subsection{Maximization in the nonpositive modes}

Throughout this section $C$ is centered, smooth and positively
curved. Write $h=h_C$. Off zero, radial transversality gives
smoothness of $j_C$ and
\[
 D^2h=2\,dj_C\otimes dj_C+2j_CD^2j_C.
\]
Homogeneity gives $D^2j_C(z)z=0$ and $dj_C(z)z=j_C(z)>0$.
On $\ker dj_C(z)$, the Hessian $D^2j_C(z)$ is a positive multiple
of the second fundamental form of the level surface. Thus $D^2h$
is positive definite off zero. It is homogeneous of degree zero,
so its eigenvalues lie in a fixed interval $[\mu,L_h]\subset(0,\infty)$.
Since $\nabla h$ extends continuously by zero, integration along
segments, split at zero if necessary, gives
\begin{equation}\label{eq:h-uniform-convexity}
 \begin{aligned}
 \ip{\nabla h(z)-\nabla h(z')}{z-z'}&\geqslant\mu|z-z'|^2,
 \\
 |\nabla h(z)-\nabla h(z')|&\leqslant L_h|z-z'|.
 \end{aligned}
\end{equation}
With $m_0$ and $M_0$ the minimum and maximum of $h$ on the unit
sphere, we also have
\begin{equation}\label{eq:h-quadratic-bounds}
 m_0|z|^2\leqslant h(z)\leqslant M_0|z|^2.
\end{equation}
For each $p$ the unique minimizer of $h(z)-\ip{p}{z}$ is
$z=\nabla h^*(p)$. Thus $\nabla h^*=(\nabla h)^{-1}$, and
\eqref{eq:h-uniform-convexity} gives
\begin{equation}\label{eq:inverse-bounds}
 |\nabla h^*(p)-\nabla h^*(p')|\leqslant\mu^{-1}|p-p'|.
\end{equation}

Write $q_\pm(v)=\frac{1}{2}\|v\|_E^2$ on $E^\pm$.
For $\tau>0$, put $F_\tau(x)=\tau\int_0^1h(x(t))\,dt$ for $x\in L^2$,
and define, for $v\in E^+$,
\begin{equation}\label{eq:reduced-K}
 K_\tau(v)=\min_{w\in E^-,\ c\in E^0}\,
       \bigl(F_\tau(v+w+c)+q_-(w)\bigr).
\end{equation}
The expression is strictly convex, weakly lower semicontinuous and
bounded below by
\[
 \tau m_0(\|v\|_2^2+\|w\|_2^2+|c|^2)+q_-(w).
\]
It therefore has a unique minimizer $(w_\tau(v),c_\tau(v))$. Set
\begin{equation}\label{eq:reduced-f}
 \begin{aligned}
 x_\tau(v)&=v+w_\tau(v)+c_\tau(v),
 \\
 f_\tau(v)&=q_+(v)-K_\tau(v).
 \end{aligned}
\end{equation}
Uniqueness makes the minimizer equivariant under time translation
and homogeneous of degree one for positive scalars. Thus $f_\tau$
is positively homogeneous of degree two, with
\begin{equation}\label{eq:reduced-direct-maximum}
 f_\tau(v)=\max_{w\in E^-,\ c\in E^0}\,
       \bigl(\act(v+w+c)-F_\tau(v+w+c)\bigr).
\end{equation}

\begin{lemma}\label{lem:negative-graph-regularity}
The map $W_\tau:E^+\to H^1\cap(E^-\oplus E^0)$,
$W_\tau=w_\tau+c_\tau$, is Lipschitz from the $L^2$ norm on $E^+$
to the $H^1$ norm and compact as a map into $E$.
\end{lemma}
\begin{proof}
Fix $v_1,v_2\in E^+$ and put $p_i=\tau\nabla h(x_\tau(v_i))$ for
$i=1,2$. Let $\Delta$ denote the difference between the corresponding
quantities at $v_1$ and $v_2$. Differentiating \eqref{eq:reduced-K}
in the constant and negative directions gives
\begin{equation}\label{eq:negative-euler}
 \begin{gathered}
 (p_i)_0=0,\\
 (p_i)_m=2\pi m\,(w_\tau(v_i))_m\qquad(m<0).
 \end{gathered}
\end{equation}
Since $\Delta x=\Delta v+\Delta w+\Delta c$, we obtain
\begin{align*}
 \tau\mu\|\Delta x\|_2^2+\|\Delta w\|_E^2
 &\leqslant\ip{\Delta p}{\Delta x}_{L^2}+\|\Delta w\|_E^2\\
 &=\ip{\Delta p}{\Delta v}_{L^2}
 \leqslant\tau L_h\|\Delta x\|_2\|\Delta v\|_2.
\end{align*}
Hence $\|\Delta x\|_2\leqslant (L_h/\mu)\|\Delta v\|_2$.
Orthogonal projection onto $E^-\oplus E^0$ gives
$\|\Delta W\|_2\leqslant\|\Delta x\|_2$, and \eqref{eq:negative-euler} yields
\[
 \|\partial_t\Delta W\|_2=\|P^-\Delta p\|_2
 \leqslant\tau L_h\|\Delta x\|_2.
\]
Since $W_\tau(0)=0$, these estimates give the asserted regularity.
Compactness follows from $H^1\hookrightarrow E$.
\end{proof}

\subsection{The index of the negative sublevel}

\begin{lemma}\label{lem:homogeneous-cone-index}
For $f_\tau$ as in \eqref{eq:reduced-f} and every $\tau>0$,
\begin{equation}\label{eq:homogeneous-cone-index}
 \FR\{v\in S^+:f_\tau(v)<0\}
 =\FR\{u\in\Lambda:\Psi_C(u)<\tau\}.
\end{equation}
\end{lemma}
\begin{proof}
The conjugate of $F_\tau$ on $L^2$ is
\[
 F_\tau^*(p)=\tau\int_0^1h^*(p/\tau)\,dt
            =\frac{1}{\tau}\int_0^1h^*(p)\,dt.
\]
Indeed $x=\nabla h^*(p/\tau)$ lies in $L^2$ by
\eqref{eq:inverse-bounds} and realizes pointwise Fenchel equality.
For $v\in E^+$ put
\begin{equation}\label{eq:positive-dual-map}
 p(v)=\tau\nabla h(x_\tau(v)),\quad U(v)=J_0p(v),\quad
 r(v)=P^+\Pi U(v).
\end{equation}
By \eqref{eq:negative-euler}, $U(v)$ has mean zero and
$\Pi U(v)=r(v)+w_\tau(v)$. By Lemma~\ref{lem:negative-graph-regularity}
and \eqref{eq:h-uniform-convexity}, the maps $U:E^+\to L^2_0$ and
$r:E^+\to E^+$ are continuous and equivariant.
Fenchel equality, Euler's identity and \eqref{eq:mixed-pairing} give
\begin{align*}
 F_\tau^*(p(v))&=F_\tau(x_\tau(v)),\\
 \ip{r(v)}{v}_E&=\ip{p(v)}{x_\tau(v)}_{L^2}+2q_-(w_\tau(v))
 =2K_\tau(v).
\end{align*}
Completing the square now gives
\begin{equation}\label{eq:cone-forward-identity}
 \begin{aligned}
 \tau^{-1}\HH_C(U(v))-\A(U(v))
 &=K_\tau(v)-q_+(r(v))\\
 &=f_\tau(v)-q_+(r(v)-v)\leqslant f_\tau(v).
 \end{aligned}
\end{equation}
Conversely, for $u\in L^2_0$, put $z=\Pi u$ and $y=P^+z$.
Fenchel's inequality at $(x_\tau(y),-J_0u)$ gives
\begin{equation}\label{eq:cone-reverse-inequality}
\begin{aligned}
 \tau^{-1}\HH_C(u)-\A(u)
 &\geqslant\ip{-J_0u}{x_\tau(y)}_{L^2}-F_\tau(x_\tau(y))\\
 &\qquad{}-q_+(y)+q_-(z^-)\\
 &=f_\tau(y)+q_-(z^--w_\tau(y))\geqslant f_\tau(y).
\end{aligned}
\end{equation}
Here \eqref{eq:mixed-pairing} applies to the $H^1$ primitive and
$x_\tau(y)\in E$. If $f_\tau(v)<0$, then
\eqref{eq:cone-forward-identity} gives $\A(U(v))>0$ and
$\Psi_C(U(v))<\tau$. Conversely, if $u\in\Lambda$ and
$\Psi_C(u)<\tau$, then $f_\tau(P^+\Pi u)<0$ by
\eqref{eq:cone-reverse-inequality}. In particular $P^+\Pi u\ne0$.
By positive homogeneity the maps from the left sublevel in
\eqref{eq:homogeneous-cone-index} to the right and back, respectively,
are well defined by
\begin{equation}\label{eq:normalized-maps}
 v\longmapsto\frac{U(v)}{\|U(v)\|_2},\qquad
 u\longmapsto\frac{P^+\Pi u}{\|P^+\Pi u\|_E}.
\end{equation}
Both are continuous and equivariant, so the indices agree.
\end{proof}

\subsection{Deforming the positive sphere}

For $0<\tau<\tau'$ consider the set
$X_{\tau'}=\{v\in S^+:f_{\tau'}(v)<0\}$.
Testing $K_\tau$ at the minimizer for $K_{\tau'}$ gives
\[
 K_{\tau'}(v)-K_\tau(v)
 \geqslant(\tau'-\tau)\int_0^1 h(x_{\tau'}(v)(t))\,dt
 \geqslant(\tau'-\tau)m_0\|v\|_2^2.
\]
The competitor $(0,0)$ gives $K_\tau(v)\leqslant\tau M_0\|v\|_2^2$.
Thus, on $S^+\setminus X_{\tau'}$,
\[
 \left(1+\frac{(\tau'-\tau)m_0}{\tau M_0}\right)K_\tau(v)
 \leqslant K_{\tau'}(v)\leqslant\frac{1}{2}.
\]
Consequently
\begin{equation}\label{eq:uniform-gap}
 f_\tau(v)=\frac{1}{2}-K_\tau(v)
 \geqslant\frac{(\tau'-\tau)m_0}{2(\tau M_0+(\tau'-\tau)m_0)}
 =:\alpha>0.
\end{equation}

\begin{proposition}\label{prop:graph-pseudoindex-bound}
Fix $0<\tau<\tau'$ and $a>0$. There are $\Theta\in\Gamma$ and $B_0<\infty$
with $\|\Theta(v)\|_E\leqslant B_0$ on $S^+$ and the following property.
If $H\in\mathcal{F}(C)$ satisfies
\begin{equation}\label{eq:graph-tail-error}
 \int_0^1\bigl(H(x(t))-\tau h(x(t))\bigr)\,dt\leqslant1
 \quad\text{for all }\|x\|_E\leqslant B_0,
\end{equation}
then we have the inclusion and the index bound
\begin{equation}\label{eq:graph-pseudoindex-bound}
 \begin{aligned}
 \Theta^{-1}\{\Phi_H<a\}\cap S^+&\subset X_{\tau'},\\
 \EH\{\Phi_H<a\}&\leqslant\FR\{u\in\Lambda:\Psi_C(u)<\tau'\}.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
With $\alpha$ from \eqref{eq:uniform-gap}, choose $R\geqslant1$
so that $R^2\alpha>a+1$. Lemma~\ref{lem:negative-graph-regularity}
gives $\|W_\tau(v)\|_E\leqslant C_0\|v\|_E$. Set $B_0=R(1+C_0)$.
For $v\in S^+\setminus X_{\tau'}$ and $0\leqslant t\leqslant1$ we have
\begin{equation}\label{eq:graph-positive-path}
 \begin{aligned}
 \act(Rv+tRW_\tau(v))
 &=R^2\bigl(q_+(v)-t^2q_-(w_\tau(v))\bigr)\\
 &\geqslant R^2f_\tau(v)\geqslant R^2\alpha.
 \end{aligned}
\end{equation}
These segments lie in the ball of radius $B_0$. Choose smooth
$[0,1]$-valued functions $\chi,\zeta$ with $\chi=0$ on
$(-\infty,R^2\alpha/2]$, $\chi=1$ on $[R^2\alpha,\infty)$,
and $\zeta$ compactly supported and one on $[0,B_0^2]$.
The equivariant field
\begin{equation}\label{eq:graph-vector-field}
 \mathcal{V}(x)=\chi(\act(x))\zeta(\|x\|_E^2)W_\tau(x^+)
\end{equation}
is globally Lipschitz by the norm cutoff and the Lipschitz bound
on $W_\tau$. The positive component stays constant along the flow
$\varphi_t$, so its time-one map is
\[
 T(x)=x+W_\tau(x^+)\int_0^1\chi(\act(\varphi_t(x)))
                              \zeta(\|\varphi_t(x)\|_E^2)\,dt.
\]
The integral is invariant and lies in $[0,1]$. The correction is
therefore compact on bounded sets and vanishes at nonpositive action
and outside a ball. Hence $T\in\Gamma$. On the segments in
\eqref{eq:graph-positive-path} both cutoffs are one. Since
$W_\tau(Rv)=RW_\tau(v)$, uniqueness gives
\begin{equation}\label{eq:graph-flow-exact}
 T(Rv)=Rx_\tau(v)\qquad(v\in S^+\setminus X_{\tau'}).
\end{equation}
For $\Theta=T\circ\delta_{R,0}$ with $\delta_{R,0}$ from
\eqref{eq:dilation}, we have $\|\Theta(v)\|_E\leqslant B_0$ on $S^+$.
For $v\in S^+\setminus X_{\tau'}$, \eqref{eq:graph-flow-exact},
\eqref{eq:graph-tail-error} and \eqref{eq:reduced-direct-maximum} give
\[
 \Phi_H(\Theta(v))\geqslant R^2 f_\tau(v)-1>a.
\]
This gives the inclusion. For the bound use
\eqref{eq:open-index} and Lemma~\ref{lem:homogeneous-cone-index}.
\end{proof}

\section{Comparison on convex bodies}\label{sec:comparison}

\subsection{The upper bound}

Since $h_C^*$ need not be even, we use the positive rays in
\eqref{eq:compact-linking} to keep the optimizing scalar in
Fenchel's inequality positive.

\begin{lemma}\label{lem:positive-ray-energy}
Let $0\in\interior C$ and let $v\in H^1$ satisfy
$\act(v)>0$ and $\HH_C(\dot{v})\leqslant b\act(v)$ for some $b>0$.
For $r>0$ and $y\in E^-\oplus E^0$,
\begin{equation}\label{eq:cone-energy-bound}
 \act(y+rv)\leqslant b\int_0^1h_C(y(t)+rv(t))\,dt.
\end{equation}
\end{lemma}
\begin{proof}
Put $x=y+rv$ and suppose $\act(x)>0$, the other case being
immediate. By \eqref{eq:mixed-pairing} and $\act(y)\leqslant0$,
\begin{align*}
 r\ip{-J_0\dot{v}}{x}_{L^2}
 &=\act(x)-\act(y)+r^2\act(v)\\
 &\geqslant2r\sqrt{\act(x)\act(v)}>0.
\end{align*}
Fenchel's inequality for $\lambda>0$ gives
\[
 \lambda\ip{-J_0\dot{v}}{x}_{L^2}-\lambda^2\HH_C(\dot{v})
 \leqslant\int_0^1 h_C(x(t))\,dt.
\]
The maximum occurs at
$\lambda=\ip{-J_0\dot{v}}{x}_{L^2}/(2\HH_C(\dot{v}))>0$. Hence
\[
 \int_0^1h_C(x(t))\,dt
 \geqslant\frac{\ip{-J_0\dot{v}}{x}_{L^2}^2}{4\HH_C(\dot{v})}
 \geqslant\frac{\act(x)}{b}.\qedhere
\]
\end{proof}

Until the approximation step assume that $C$ is centered, smooth
and positively curved. Write $h=h_C$. Given $\delta>0$, choose a
smooth convex function $f:\R\to[0,\infty)$ satisfying
\begin{equation}\label{eq:cap-profile}
 \begin{aligned}
 f(r)&=0 &&(r\leqslant1+\delta),\\
 0&<f'(r)\leqslant1 &&(r>1+\delta),\\
 f(r)&=r-\kappa &&(r\geqslant1+2\delta),
 \end{aligned}
\end{equation}
where $1+\delta<\kappa<1+2\delta$. For $f''$ take a smooth probability
density supported on $[1+\delta,1+2\delta]$ and positive inside.
Integrate twice from $1+\delta$. Then $\kappa$ is the mean of the
density and $r-\kappa\leqslant f(r)\leqslant r$ for $r\geqslant0$.

\begin{proposition}\label{prop:upper}
For every $k\in\N$, $\cEH_k(C)\leqslant s_k(C)$.
\end{proposition}
\begin{proof}
Fix $b>s_k(C)$. By Lemma~\ref{lem:compact-detection} the strict
sublevel $\{u\in\Lambda:\Psi_C(u)<b\}$ contains a compact invariant
set $K$ of index at least $k$. Put $V=\Pi K$ and
$\mathcal{W}=\{rv:r>0,\ v\in V\}$. The continuous equivariant map
$\Pi:K\to\mathcal{W}$ has compact image $V$, and $\FR(\mathcal{W})\geqslant k$.
For $v\in V$ we have $\HH_C(\dot{v})<b\act(v)$, so
Lemma~\ref{lem:positive-ray-energy} and \eqref{eq:compact-linking} give
\begin{equation}\label{eq:upper-linking}
 \begin{aligned}
 \act(x)&\leqslant b\int_0^1 h(x(t))\,dt
       &&(x\in E^-+E^0+\mathcal{W}),\\
 \EH(E^-+E^0+\mathcal{W})&\geqslant k.
 \end{aligned}
\end{equation}
Choose $B>\max\{\pi,bM_0\}$ outside $\pi\N$ and a smooth radial
cutoff $0\leqslant\chi\leqslant1$ vanishing near $C$ and equal to
one outside a ball. Since $B|z|^2\geqslant bh(z)$,
\begin{equation}\label{eq:majorant}
 H(z)=(1-\chi(z))bf(h(z))+\chi(z)B|z|^2
 \geqslant b(h(z)-\kappa).
\end{equation}
This $H$ belongs to $\mathcal{F}(C)$ and preserves every orthogonal
symmetry of $C$. On $E^-+E^0+\mathcal{W}$, \eqref{eq:upper-linking}
gives $\Phi_H\leqslant b\kappa$. Hence $\cEH_k(C)\leqslant b\kappa$
by \eqref{eq:minimax}. Let $\delta\downarrow0$, so that $\kappa\to1$,
and then $b\downarrow s_k(C)$.
\end{proof}

\subsection{The characteristic spectrum}

Let $\phi^t$ be the flow of $J_0\nabla h$ on $\partial C$ and
$\mathcal{S}(C)$ its set of positive periods, including multiples.
Euler's identity gives $\lambda_0(J_0\nabla h)=h=1$ on $\partial C$,
so periods equal actions.

\begin{lemma}\label{lem:spectrum-gap}
$\mathcal{S}(C)$ is closed and has measure zero in $(0,\infty)$.
\end{lemma}
\begin{proof}
Closedness follows from compactness of $\partial C$ and continuity
of the flow. To apply Sard's theorem, consider
\[
 F:(0,\infty)\times\partial C\longrightarrow\R,\qquad
 F(t,z)=t-\frac{1}{2}\omega_0(z,\phi^t(z)).
\]
The flow preserves $\lambda_0|_{\partial C}$ by Cartan's formula,
since $\iota_{J_0\nabla h}\omega_0=-dh$ and
$\lambda_0(J_0\nabla h)=h$. At a return $\phi^t(z)=z$, for every
$v\in T_z\partial C$ we have
\begin{align*}
 \partial_t F(t,z)&=1-\lambda_0(z)[J_0\nabla h(z)]=0,\\
 d_zF(t,z)[v]&=\lambda_0(z)[v]-\lambda_0(z)[d\phi^t(z)v]=0.
\end{align*}
Every period $t=F(t,z)$ is a critical value. Apply Sard's theorem.
\end{proof}

\subsection{A common quadratic part and small positive actions}\label{sec:fixed-cap}

We join a Hamiltonian satisfying \eqref{eq:graph-tail-error} to
one dominating a prescribed $H$. Along this family, one-periodic
orbits of small positive action come from characteristics on $\partial C$.
We use the relation between action and period both for the lower
bound and in Section~\ref{r:sec:dual-spectrality}.

\begin{lemma}\label{lem:comparison-family}
Fix $H\in\mathcal{F}(C)$ and $\tau,B,\zeta>0$. For every sufficiently
small $\delta>0$ choose $f$ as in \eqref{eq:cap-profile}. There are
$M>\tau$ and, for every sufficiently large $b\notin\pi\N$,
a family $\widehat{H}_s\in\mathcal{F}(C)$, $\tau\leqslant s\leqslant M$,
preserving all orthogonal symmetries of $C$. The functions
$\widehat{H}_s-b|\cdot|^2$ have support in a common ball and
depend continuously on $s$ in the uniform norm. With $A_s=s f(h)$,
\begin{equation}\label{eq:comparison-family}
 \begin{gathered}
 H\leqslant\widehat{H}_M,\qquad \widehat{H}_s\geqslant A_s,\\
 \int_0^1(\widehat{H}_s-A_s)(x(t))\,dt<\zeta
 \qquad(\|x\|_E\leqslant B).
 \end{gathered}
\end{equation}
If a one-periodic orbit $x$ of $\widehat{H}_s$ has action
$0<d=\Phi_{\widehat{H}_s}(x)\leqslant\tau$, then $h(x)\equiv r$
with $1+\delta<r\leqslant1+2\delta$. For $y=x/\sqrt{r}$ and
$P=s f'(r)$ we have
\begin{equation}\label{eq:small-action}
 \begin{gathered}
 \dot{y}=P J_0\nabla h(y),\qquad y(t)\in\partial C,\\
 (1+\delta)P\leqslant d\leqslant(1+2\delta)P.
 \end{gathered}
\end{equation}
In particular, given $c\in(0,\tau)\setminus\mathcal{S}(C)$, for
all sufficiently small $\delta$ no member of the family has a
one-periodic orbit of action $c$.
\end{lemma}
\begin{proof}
Since $H$ vanishes near $C$, we may take $\delta$ so small that
$H=0$ on $\{h\leqslant1+2\delta\}$. The ratio $H/f(h)$ is bounded on
$\{h\geqslant1+2\delta\}$ by \eqref{eq:h-quadratic-bounds} and
quadratic growth at infinity. Choose $M>\tau$ with $H\leqslant A_M$.
Each $A_s$ is smooth since it vanishes near $C$.

Take $b>\max\{\pi,MM_0\}$ outside $\pi\N$. Choose $R$ and then $L$
so that
\[
 m_0R^2>1+2\delta,\qquad bC_4^4B^4/R^2<\zeta,\qquad
 L>\max\{bR^2,\tau\}.
\]
Use the same convex function $f$ to join $A_s$ to a radial quadratic.
Put
\[
 \xi_s(z)=b|z|^2-L-A_s(z),\qquad G_s(z)=A_s(z)+f(\xi_s(z)).
\]
Then $G_s=A_s$ on $|z|\leqslant R$. Since
$\xi_s(z)\geqslant(b-MM_0)|z|^2-L$, some $R_2>R$ independent of
$s$ satisfies
\[
 G_s(z)=b|z|^2-L-\kappa\qquad(|z|\geqslant R_2).
\]
To remove the constant, choose a smooth nonincreasing
$\chi:[0,\infty)\to[0,1]$ equal to one on $[0,1]$ and zero on
$[2,\infty)$. Choose $T>R_2^2$ large enough that
$(L+\kappa)\|\chi'\|_\infty/T<\operatorname{dist}(b,\pi\Z)$ and set
\[
 \widehat{H}_s(z)=G_s(z)+(L+\kappa)\bigl(1-\chi(|z|^2/T)\bigr).
\]
Each $\widehat{H}_s$ preserves the orthogonal symmetries of $C$
and satisfies $\widehat{H}_s(z)=b|z|^2$ for $|z|^2\geqslant2T$.

Joint continuity on the compact set $[\tau,M]\times\{|z|^2\leqslant2T\}$
gives uniform continuity.
Since $0\leqslant f(t)\leqslant\max\{t,0\}$, we have
$A_s\leqslant G_s\leqslant b|z|^2$. The same bounds hold for
$\widehat{H}_s$ by the radial formula. Thus
\[
 \int_0^1(\widehat{H}_s-A_s)(x(t))\,dt
 \leqslant b\int_{\{|x|>R\}}|x|^2\,dt
 \leqslant\frac{b}{R^2}\|x\|_4^4<\zeta
 \qquad(\|x\|_E\leqslant B),
\]
proving \eqref{eq:comparison-family}.

Consider a one-periodic orbit of action $0<d\leqslant\tau$.
On $|z|\geqslant R_2$ we have $\widehat{H}_s(z)=q(|z|^2)$ with
$q(r)=br-(L+\kappa)\chi(r/T)$. Since $q'(r)\notin\pi\Z$, the
trajectory $t\mapsto e^{2tq'(|z|^2)J_0}z$ stays on its sphere
and does not return at time one. Our orbit therefore lies in
$|z|<R_2$, where $\widehat{H}_s=G_s$.

On $\{h>1+2\delta\}$ we have $A_s=s(h-\kappa)$, so the action
density along the orbit there is
\begin{align*}
 \frac{1}{2}\ip{\nabla G_s(z)}{z}-G_s(z)
 &=(1-f'(\xi_s))s\kappa+f'(\xi_s)L\\
 &\qquad{}+\xi_s f'(\xi_s)-f(\xi_s)\\
 &\geqslant\min\{s\kappa,L\}>\tau.
\end{align*}
Indeed $0\leqslant f'\leqslant1$ and convexity gives
$\xi_s f'(\xi_s)-f(\xi_s)\geqslant-f(0)=0$.

The orbit must therefore meet $\{h\leqslant1+2\delta\}$.
This set lies in $|z|<R$, where $G_s=A_s$. Since the $A_s$-flow
preserves $h$, uniqueness of solutions gives $h(x)\equiv r\leqslant1+2\delta$.
For $r\leqslant1+\delta$ the action would be zero. Thus
$P=s f'(r)>0$ and $\dot{x}=P J_0\nabla h(x)$. Homogeneity gives
the equation for $y$ in \eqref{eq:small-action}. By Euler's identity
and convexity,
\[
 d=s\bigl(rf'(r)-f(r)\bigr),\qquad
 0\leqslant f(r)\leqslant(r-1-\delta)f'(r).
\]
This proves the bounds in \eqref{eq:small-action}. Since
$P\in\mathcal{S}(C)$, action $c$ would require a period in
$[c/(1+2\delta),c]$. Lemma~\ref{lem:spectrum-gap} excludes this
for small $\delta$.
\end{proof}

\subsection{The lower bound and approximation}

\begin{proposition}\label{thm:smooth}
For every centered, smooth, positively curved $C$ and every $k\in\N$,
$\cEH_k(C)=s_k(C)$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:upper} it remains to prove the lower bound.
Fix $H\in\mathcal{F}(C)$ and choose
\[
 0<c<a<\tau<\tau'<s_k(C),\qquad c\notin\mathcal{S}(C).
\]
Take $B_0$ from Proposition~\ref{prop:graph-pseudoindex-bound}.
Apply Lemma~\ref{lem:comparison-family} with $B=B_0$, $\zeta=1$,
$b>\pi\lceil k/n\rceil$ and $\delta$ small enough to exclude
action $c$. Since $A_\tau\leqslant\tau h$,
\eqref{eq:comparison-family} implies \eqref{eq:graph-tail-error}
for $\widehat{H}_\tau$. By \eqref{eq:graph-pseudoindex-bound},
\begin{equation}\label{eq:initial-bound}
 \EH\{\Phi_{\widehat{H}_\tau}<a\}
 \leqslant\FR\{u\in\Lambda:\Psi_C(u)<\tau'\}<k.
\end{equation}
Thus $\cEH_k(\widehat{H}_\tau)\geqslant a>c$. By
Proposition~\ref{prop:eh-facts} and the choice of $b$, the function
$s\mapsto\cEH_k(\widehat{H}_s)$ is finite and continuous.

Each value is critical for $\Phi_{\widehat{H}_s}$, so the function
cannot cross $c$ by Lemma~\ref{lem:comparison-family}.
Since $H\leqslant\widehat{H}_M$, monotonicity gives
\[
 \cEH_k(H)\geqslant\cEH_k(\widehat{H}_M)>c.
\]
Taking the infimum over $H$ gives $\cEH_k(C)\geqslant c$.
Let $c\uparrow s_k(C)$ outside the null set $\mathcal{S}(C)$,
using \eqref{eq:finite} and Lemma~\ref{lem:spectrum-gap}.
\end{proof}

\begin{lemma}\label{lem:convex-approximation}
Every centered convex body $C$ admits smooth positively curved
approximants $D_\varepsilon$ preserving all its orthogonal
symmetries, with
\begin{equation}\label{eq:sandwich}
 \sqrt{1-\eta_\varepsilon}\,C\subset D_\varepsilon\subset C,
 \qquad 0<\eta_\varepsilon<1,\quad \eta_\varepsilon\to0.
\end{equation}
\end{lemma}
\begin{proof}
Choose a smooth radial nonnegative mollifier $\rho_\varepsilon$
of mass one supported in $B^{2n}(\varepsilon)$.
Put
\[
 g_\varepsilon(z)=(h_C*\rho_\varepsilon)(z)+\varepsilon|z|^2,
 \qquad D_\varepsilon=\{g_\varepsilon\leqslant1\}.
\]
Then $D^2g_\varepsilon\geqslant2\varepsilon I$ and
$g_\varepsilon\to h_C$ locally uniformly. The mollifier has
barycenter zero, so Jensen's inequality gives $g_\varepsilon\geqslant h_C$
and $D_\varepsilon\subset C$. On $\{g_\varepsilon=1\}$ convexity
gives, for small $\varepsilon$,
\[
 \ip{\nabla g_\varepsilon(z)}{z}\geqslant1-g_\varepsilon(0)>0.
\]
Thus $D_\varepsilon$ is smooth and positively curved. Put
$\eta_\varepsilon=\varepsilon+\sup_C(g_\varepsilon-h_C)\to0$.
Then $\{h_C\leqslant1-\eta_\varepsilon\}\subset D_\varepsilon\subset C$,
which proves \eqref{eq:sandwich}. Both terms of $g_\varepsilon$
preserve every orthogonal symmetry of $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For centered $C$, both selectors are positive and finite by comparison
with inner and outer balls, \eqref{eq:finite} and Proposition~\ref{thm:smooth}.
For $I_k\in\{s_k,\cEH_k\}$, monotonicity and homogeneity give
\begin{equation}\label{eq:selector-sandwich}
 (1-\eta_\varepsilon)I_k(C)\leqslant I_k(D_\varepsilon)
 \leqslant I_k(C)
\end{equation}
by Lemma~\ref{lem:convex-approximation}. The selectors agree on
$D_\varepsilon$ by Proposition~\ref{thm:smooth}, hence also on $C$.
For $p\in\interior C$, \eqref{eq:EH-properties} gives
$s_k(C-p)=\cEH_k(C-p)=\cEH_k(C)$.
\end{proof}

In particular, \eqref{eq:ellipsoid} recovers
$\cEH_k(E(\bm{a}))=\mu_k(\bm{a})$ \cite[Proposition~4]{EH90}.
The selectors are continuous in the Hausdorff distance $d_{\mathrm{H}}$.
Indeed, after a common translation, suppose $B^{2n}(r)\subset C$
and $d_{\mathrm{H}}(C,D)=\delta<r$. Then
$|\sigma_D(v)-\sigma_C(v)|\leqslant\delta|v|
\leqslant(\delta/r)\sigma_C(v)$. Monotonicity and homogeneity
applied to $(1-\delta/r)C\subset D\subset(1+\delta/r)C$ give
\[
 (1-\delta/r)^2s_k(C)\leqslant s_k(D)\leqslant(1+\delta/r)^2s_k(C).
\]

\section{Brake loops and the real dual action}\label{r:sec:rc-dual}

\subsection{The involution and the choice of coordinates}

Let $\rho C=C$ and $L=\Fix(\rho)$. If $z\in\interior C$, then
$(z+\rho z)/2\in L\cap\interior C$. We first take $C$ centered.
The spaces of brake loops and velocities are
\begin{equation}\label{r:eq:rc-real-spaces}
 \begin{aligned}
 \Erho&=\{x\in E:x(-t)=\rho x(t)\},\\
 V_\rho&=\{u\in L^2_0:u(-t)=-\rho u(t)\},\\
 \Lambda_\rho&=\Lambda\cap V_\rho.
 \end{aligned}
\end{equation}
The symmetries in \eqref{r:eq:rc-real-spaces} hold almost everywhere.
For $u\in V_\rho$ the loops $\rho(\Pi u)(-t)$ and $(\Pi u)(t)$
have the same derivative and mean. Thus the primitive
$\Pi:V_\rho\to H^1_0\cap\Erho$ is an isomorphism with inverse
differentiation. Both commute with the half-period shift $\sigma$.

For a linear symplectic map $S$, put $\widehat{\rho}=S\rho S^{-1}$.
The map
\begin{equation}\label{r:eq:covariance}
 \Lambda_\rho\longrightarrow\Lambda_{\widehat{\rho}},\qquad
 u\longmapsto Su/\|Su\|_2
\end{equation}
is a $\sigma$-equivariant homeomorphism with inverse given by
$S^{-1}$ followed by normalization. The identities
\[
 h_{SC}^*(p)=h_C^*(S^Tp),\qquad -J_0S=S^{-T}(-J_0),\qquad
 \Pi(Su)=S\Pi u
\]
give $\HH_{SC}(Su)=\HH_C(u)$ and $\A(Su)=\A(u)$. Hence
\eqref{r:eq:covariance} carries $\Psi_C$ to $\Psi_{SC}$.

By anti-symplecticity the complementary eigenspaces
$L_\pm=\ker(\rho\mp I)$ are isotropic, hence Lagrangian.
Dual bases for $\omega_0:L_+\times L_-\to\R$ give a symplectic
map $A$ with
\begin{equation}\label{r:eq:rc-normal-form}
 A\rho_0=\rho A,\qquad A(\R^n)=L.
\end{equation}
With $J=AJ_0A^{-1}$ we have $\rho J=-J\rho$. In the metric
$\omega_0(\cdot,J\cdot)$, $A$ is an isometry from Euclidean space
and $\rho$ is orthogonal. We use these adapted coordinates from
now on, writing $C$ for $A^{-1}C$ and $\rho$ for $\rho_0$.
Thus $L=\R^n$, $J$ is represented by $J_0$ and both $h_C$ and
$h_C^*$ are $\rho$-invariant. Balls and quadratic Hamiltonians
use the adapted norm.

The isometric involution $(\mathcal{R}x)(t)=\rho x(-t)$ of $E$
has fixed space $\Erho$. Since $\rho$ acts by complex conjugation,
\eqref{eq:E} restricts to
\begin{equation}\label{r:eq:rc-fourier}
 \begin{aligned}
 x(t)&=\sum_{m\in\Z}e^{2\pi mJ_0t}x_m,\qquad x_m\in L,\\
 \Erho&=\Erho^-\oplus\Erho^0\oplus\Erho^+,\qquad \Erho^0=L.
 \end{aligned}
\end{equation}
Velocity coefficients lie in $JL=i\R^n$. A translation by $\theta$
preserves the first brake mode only if $\sin(2\pi\theta)=0$.
The nontrivial translation is therefore
\begin{equation}\label{r:eq:rc-halfshift}
 (\sigma x)(t)=x(t+1/2),\qquad (\sigma x)_m=(-1)^m x_m,
\end{equation}
and likewise on velocities.

An absolutely continuous brake loop $x$ meets $L$ at times $0$
and $1/2$. Since $\rho^*\lambda_0=-\lambda_0$, its action over
the full period satisfies
\begin{equation}\label{r:eq:full-action}
 \int_x\lambda_0=2\int_0^{1/2}\lambda_0(x(t))[\dot{x}(t)]\,dt.
\end{equation}

\subsection{The minimum of the dual action}

\begin{proposition}\label{r:prop:rc-dual-minimum}
Suppose $B^{2n}(r)\subset C\subset B^{2n}(R)$ in adapted coordinates,
with $r>0$. Then
\begin{equation}\label{r:eq:rc-beta}
 \pi r^2\leqslant\beta_\rho(C):=\min_{\Lambda_\rho}\Psi_C
 =\min_{\substack{u\in V_\rho\\\A(u)=1}}\HH_C(u)\leqslant\pi R^2.
\end{equation}
\end{proposition}
\begin{proof}
The two constrained problems correspond under the inverse
rescalings $u\mapsto u/\sqrt{\A(u)}$ on $\Lambda_\rho$ and
$v\mapsto v/\|v\|_2$ on $\{v\in V_\rho:\A(v)=1\}$.
By the estimates in Section~\ref{sec:dual-action} and
\eqref{eq:ellipsoid-Fourier},
$\HH_C(u)\geqslant r^2\|u\|_2^2/4$ and $\A(u)\leqslant\|u\|_2^2/(4\pi)$.
A first positive mode with coefficient in $JL$ gives the upper bound.

The operator $J\Pi:V_\rho\to V_\rho$ is compact and self-adjoint,
since its Fourier multipliers are $1/(2\pi m)$ for $m\ne0$.
Thus $\A(u)=\ip{J\Pi u}{u}_{L^2}/2$ is weakly continuous on
bounded sets. A minimizing sequence on $\{\A=1\}$ is bounded
and has a weakly convergent subsequence with limit on this same
level. The continuous convex functional $\HH_C$ is weakly lower
semicontinuous, so the limit attains the minimum.
\end{proof}

Under $u\mapsto\Pi u$ the second minimum in \eqref{r:eq:rc-beta}
is that of Jin and Lu \cite[(7.1)--(7.2), Proposition~7.1 with $p=2$]{JL20},
with the full action \eqref{r:eq:full-action} as in their formula (1.8).

\section{The mod-two index and the quarter-period cut}\label{r:sec:index}

\subsection{The real selectors}\label{r:sec:real-sublevels}

For the half-period shift \eqref{r:eq:rc-halfshift}, use
$E\Z_2=S(\ell^2(\R))$ with its antipodal action. The first
Stiefel--Whitney class $w\in H^1(B\Z_2;\F)$ of the universal
sign line generates $H^*(B\Z_2;\F)=\F[w]$
\cite[Theorem~3.19]{Hat02}. As in Section~\ref{sec:indices}, pull
back along the Borel projection
\[
 p_X:X_{\Z_2}=E\Z_2\times_{\Z_2}X\longrightarrow B\Z_2,\qquad
 [z,x]\longmapsto[z].
\]
The cohomological index \cite[\S6]{FR78} is
\begin{equation}\label{r:eq:index}
 \FRrho(X)=\sup\{j\in\N:p_X^*(w^{j-1})\ne0
               \text{ in }H^{j-1}(X_{\Z_2};\F)\}.
\end{equation}
The empty set has index zero, and naturality gives monotonicity
under equivariant maps. A fixed point gives a section of $p_X$,
hence infinite index. The antipodal sphere in $\R^d$ has index $d$.
For $d>0$ its sphere bundle has mod-two Euler class $w^d$, so
$\ker p_X^*=(w^d)$ by the Gysin sequence as in
Lemma~\ref{lem:weighted-index}. For $d=0$ the sphere is empty.

With the index \eqref{r:eq:index}, define for centered invariant $C$
\begin{equation}\label{r:eq:selector}
 s_k(C,\rho)=\inf\{a>0:\FRrho\{u\in\Lambda_\rho:\Psi_C(u)<a\}
            \geqslant k\},\qquad k\in\N.
\end{equation}
Thus $s_1(C,\rho)=\beta_\rho(C)$ since every nonempty space has
index at least one. Monotonicity and quadratic homogeneity follow
from \eqref{eq:support} as in Section~\ref{sec:dual-action}.

\subsection{Fixed velocities and the quarter-period cut}\label{r:sec:bounds}

For $u\in V_\rho$ let $x$ be the continuous representative of $\Pi u$.
Then $x(-t)=\rho x(t)$ for every $t$. Define the endpoint difference
\begin{equation}\label{r:eq:cut}
 \begin{aligned}
 D:V_\rho&\longrightarrow L_-=\ker(I+\rho),\\
 D(u)&=x(1/4)-x(-1/4)=\int_{-1/4}^{1/4}u(t)\,dt.
 \end{aligned}
\end{equation}
The integral gives $|D(u)|\leqslant\|u\|_2/\sqrt{2}$. The brake
symmetry exchanges the endpoints, and $u$ has mean zero. Hence
\[
 \rho D(u)=-D(u),\qquad
 D(\sigma u)=\int_{1/4}^{3/4}u(t)\,dt=-D(u).
\]

\begin{proposition}\label{r:prop:dual-terminal}
For every centered invariant convex body,
\begin{equation}\label{r:eq:cut-minimum}
 \min_{\Lambda_\rho\cap\ker D}\Psi_C
 =\min_{\Lambda_\rho\cap\Fix(\sigma)}\Psi_C=2\beta_\rho(C).
\end{equation}
The half-period shift acts freely on the strict sublevel at this
value, and
\begin{equation}\label{r:eq:terminal-index}
 \begin{gathered}
 \FRrho\{u\in\Lambda_\rho:\Psi_C(u)<2\beta_\rho(C)\}\\
 =\#\{k\in\N:s_k(C,\rho)<2\beta_\rho(C)\}\leqslant n.
 \end{gathered}
\end{equation}
The closed sublevel at $2\beta_\rho(C)$ and all larger strict
sublevels have infinite index. In particular
\eqref{r:eq:plateau-bounds} holds.
\end{proposition}
\begin{proof}
Since $D(\sigma u)=-D(u)$, we have $\Fix(\sigma)\subset\ker D$.
Take a minimizer $v\in\Lambda_\rho$ from
Proposition~\ref{r:prop:rc-dual-minimum}.
The velocity $v^{(2)}(t)=v(2t)$ lies in $V_\rho$ and is fixed by
$\sigma$. As $\Pi(v^{(2)})(t)=(\Pi v)(2t)/2$,
\[
 \|v^{(2)}\|_2=1,\qquad
 \HH_C(v^{(2)})=\HH_C(v),\qquad \A(v^{(2)})=\frac{1}{2}\A(v).
\]
Thus $\Psi_C(v^{(2)})=2\beta_\rho(C)$. It remains to bound
$\Psi_C$ from below on $\Lambda_\rho\cap\ker D$.

Let $u\in\Lambda_\rho\cap\ker D$ and put $x=\Pi u$. Then
$x(-1/4)=x(1/4)=x(3/4)\in L$.
For $i=0,1$, traverse the arc over $I_i=[i/2-1/4,i/2+1/4]$
in time one, as in Figure~\ref{fig:cut}. Put
\begin{equation}\label{r:eq:cut-loops}
 y_i(t)=x(i/2+t/2),\qquad -1/2\leqslant t\leqslant1/2,
\end{equation}
and extend each $y_i$ periodically. The endpoint traces agree,
so $y_i\in H^1$. Since $i/2$ and $-i/2$ agree modulo one,
\[
 y_i(-t)=x(-i/2-t/2)=\rho y_i(t).
\]
Thus $\dot{y}_i\in V_\rho$, with
$\dot{y}_i(t)=u(i/2+t/2)/2$ almost everywhere on $[-1/2,1/2]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.55pt,
                    >={Stealth[length=5.2pt,width=4.2pt]}]
  \draw (0,0) circle (1);
  \foreach \a in {-47,133}
    \draw[->] (\a:1) arc (\a:\a+20:1);
  \foreach \a/\lab/\pos in {0/0/right,90/{1/4}/above,
                              180/{1/2}/left,270/{-1/4}/below}
    \fill (\a:1) circle (1.35pt) node[\pos=2pt] {$\lab$};
  \node at ( .48,0) {$I_0$};
  \node at (-.48,0) {$I_1$};
  \draw[->] (1.85,0) -- (4.25,0)
      node[midway,above=3pt] {$-1/4\sim 1/4$};
  \begin{scope}[shift={(7,0)}]
    \draw (-1,0) circle (1) (1,0) circle (1);
    \draw[->] (-1,0) ++(43:1) arc (43:63:1);
    \draw[->] (1,0) ++(223:1) arc (223:243:1);
    \fill (-2,0) circle (1.35pt) node[left=2pt] {$0$};
    \fill (2,0) circle (1.35pt) node[right=2pt] {$0$};
    \fill (0,0) circle (1.35pt);
    \node at (-1,0) {$y_1$};
    \node at ( 1,0) {$y_0$};
    \draw[thin] (0,.24) -- (0,1) node[above=2pt] {$\pm 1/2$};
  \end{scope}
\end{tikzpicture}
\caption{Identifying $-1/4$ and $1/4$ on the parameter circle of
$x$ closes each arc $I_i$. The parameter on the circle of $y_i$
is $2s-i$ modulo one for $s\in I_i$.}
\label{fig:cut}
\end{figure}

Since $\int_0^1\dot{y}_i=0$, subtracting the mean of $y_i$ leaves
its action unchanged. Set $s=i/2+t/2$ in \eqref{r:eq:cut-loops}.
Positive homogeneity of $h_C^*$ gives
\begin{align*}
 \A(\dot{y}_i)&=\int_{I_i}\lambda_0(x(s))[u(s)]\,ds,\\
 \HH_C(\dot{y}_i)&=2\int_{I_i}h_C^*\bigl(-Ju(s)/2\bigr)\,ds
 =\frac{1}{2}\int_{I_i}h_C^*(-Ju(s))\,ds.
\end{align*}
For every $v\in V_\rho$ we have $\HH_C(v)\geqslant\beta_\rho(C)\A(v)$.
Indeed, apply \eqref{r:eq:rc-beta} to $v/\sqrt{\A(v)}$ if $\A(v)>0$
and use $\HH_C(v)\geqslant0$ otherwise. Thus even if one arc is
constant or has negative action,
\[
 \frac{1}{2}\HH_C(u)=\sum_{i=0}^1\HH_C(\dot{y}_i)
 \geqslant\beta_\rho(C)\sum_{i=0}^1\A(\dot{y}_i)
 =\beta_\rho(C)\A(u).
\]
This proves \eqref{r:eq:cut-minimum}.

On $X=\{u\in\Lambda_\rho:\Psi_C(u)<2\beta_\rho(C)\}$ the map
$D$ in \eqref{r:eq:cut} therefore never vanishes. Its normalization
$u\mapsto D(u)/|D(u)|$ is equivariant for the antipodal action on
the unit sphere in $L_-$. Since $\dim L_-=n$, naturality gives
$p_X^*(w^n)=0$ and $\FRrho(X)\leqslant n$.
At $2\beta_\rho(C)$ the closed sublevel contains the fixed point
$v^{(2)}$, so it and every larger strict sublevel have infinite index.
For $k>n$ the infimum in \eqref{r:eq:selector} is therefore taken
over $(2\beta_\rho(C),\infty)$. Monotonicity in $k$ and
$s_1(C,\rho)=\beta_\rho(C)$ give \eqref{r:eq:plateau-bounds}.

If $\FRrho(X)\geqslant k$, Lemma~\ref{lem:compact-detection} gives
a compact invariant $K\subset X$ with $p_K^*(w^{k-1})\ne0$.
Choose $\max_K\Psi_C<a<2\beta_\rho(C)$. The strict sublevel at $a$
contains $K$, so $s_k(C,\rho)\leqslant a<2\beta_\rho(C)$.
Conversely, if $s_k(C,\rho)<2\beta_\rho(C)$, some strict sublevel
below $2\beta_\rho(C)$ already has index at least $k$ and lies in $X$.
This proves \eqref{r:eq:terminal-index}.
\end{proof}

If $B^{2n}(r)\subset C\subset B^{2n}(R)$, combining
\eqref{r:eq:rc-beta} with \eqref{r:eq:plateau-bounds} gives the bounds
$\pi r^2\leqslant s_k(C,\rho)\leqslant2\pi R^2$ for every $k$.

\subsection{The real selectors of an ellipsoid}\label{r:sec:examples}

\begin{proposition}\label{r:prop:real-ellipsoid}
For the ellipsoid \eqref{eq:ellipsoid-definition} and the standard
involution $\rho_0$,
\begin{equation}\label{r:eq:ellipsoid-index}
 \FRrho\{u\in\Lambda_{\rho_0}:\Psi_{E(\bm{a})}(u)<b\}=
 \begin{cases}
 \#\{j:a_j<b\},&0<b\leqslant2a_1,\\
 \infty,&b>2a_1.
 \end{cases}
\end{equation}
Consequently the selectors satisfy \eqref{r:eq:ellipsoid-intro}.
\end{proposition}
\begin{proof}
In \eqref{eq:ellipsoid-quadratic} the velocity coefficients
$u_{jm}$ now lie in $i\R$. The deformation
\eqref{eq:ellipsoid-retraction} commutes with $\sigma$ and retracts
the strict sublevel onto the sphere of the real span of the
modes with $m>0$ and $ma_j<b$. Modes with $ma_j=b$ stay in the
nonnegative complement. For $b\leqslant2a_1$ only $m=1$ can occur,
giving $\#\{j:a_j<b\}$ sign lines. For $b>2a_1$ the second mode in
the first coordinate is fixed. This proves \eqref{r:eq:ellipsoid-index}
by Section~\ref{r:sec:real-sublevels}.
\end{proof}

For instance, the ordinary and real sequences of $E(a,2a)$ are
\[
 (a,2a,2a,3a,4a,4a,\ldots)\qquad\text{and}\qquad
 (a,2a,2a,2a,\ldots)
\]
by \eqref{eq:ellipsoid} and \eqref{r:eq:ellipsoid-intro}.

\section{The Hamiltonian minimax on brake loops}\label{r:sec:eh}

\subsection{Deformations, linking and fixed modes}

Put $\Srho=S^+\cap\Erho$. Let $\Gammarho$ be the group of all
homeomorphisms of $\Erho$ satisfying \eqref{eq:deformation} and
its boundedness, compactness and cutoff conditions on $\Erho$,
with $\sigma$ in place of the circle action. For a
$\sigma$-invariant set $V\subset\Erho$ define
\begin{equation}\label{r:eq:pseudoindex}
 \EHrho(V)=\inf_{\Theta\in\Gammarho}
 \inf_{\substack{O\supset V\cap\Theta(\Srho)\\
                  O\text{ open, invariant in }\Erho}}\FRrho(O).
\end{equation}
The normalized positive projection in the proof of
\eqref{eq:open-index} preserves the brake condition and commutes
with $\sigma$. Hence for open invariant $V$,
\begin{equation}\label{r:eq:open-slice-real}
 \EHrho(V)=\inf_{\Theta\in\Gammarho}
            \FRrho(\Theta^{-1}(V)\cap\Srho).
\end{equation}

Let $V\subset\{x\in\Erho:\act(x)>0\}$ be compact and invariant,
and put \mbox{$\mathcal{W}=\{rv:r>0,\ v\in V\}$}. Then
\begin{equation}\label{r:eq:compact-linking}
 \EHrho(\Erho^-+L+\mathcal{W})\geqslant\FRrho(\mathcal{W}).
\end{equation}
Indeed, $\sigma$ preserves each Fourier mode in \eqref{r:eq:rc-fourier}.
Over $\F$ the bundle associated to $D_N\oplus\R$ has a Thom class
even in the presence of the fixed modes. For $\Theta\in\Gammarho$
and a neighborhood $O$ in \eqref{r:eq:pseudoindex} for
$\Erho^-+L+\mathcal{W}$, apply Lemma~\ref{lem:linking} to
$\Theta^{-1}$, $\Theta^{-1}(O)$ and $\xi=w^{j-1}$. Every power
detected on $\mathcal{W}$ is detected on $O$, giving
\eqref{r:eq:compact-linking} even for infinite index.

For any $\rho$-invariant convex body $C$ put
$\mathcal{F}_\rho(C)=\{H\in\mathcal{F}(C):H\circ\rho=H\}$
in adapted coordinates. Restrict $\Phi_H$ in \eqref{eq:Phi}
to $\Erho$ and define
\begin{equation}\label{r:eq:eh-definition}
 \begin{aligned}
 \cEH_k(H,\rho)
  &=\inf\{a\in\R:\EHrho(\{x\in\Erho:\Phi_H(x)<a\})\geqslant k\},\\
 \cEH_k(C,\rho)&=\inf_{H\in\mathcal{F}_\rho(C)}\cEH_k(H,\rho).
 \end{aligned}
\end{equation}
The equivalent minimax formula \eqref{eq:minimax} holds with
$\EHrho$ on $\Erho$.

\begin{proposition}\label{r:prop:ham-properties}
For $H\in\mathcal{F}_\rho(C)$ with outer slope $b$, all
$\cEH_k(H,\rho)$ are positive. They are finite for every $k$
if $b>2\pi$, and precisely for $k\leqslant n$ if $\pi<b<2\pi$.
Every finite value is attained at a one-periodic brake orbit of $H$.
Hamiltonian monotonicity and \eqref{eq:eh-bounded-perturbation}
hold for the real selectors. On invariant bodies the capacities
are monotone, homogeneous of degree two and invariant under
translations by $p\in L$.
\end{proposition}
\begin{proof}
Sublevel inclusions and inclusion of Hamiltonian classes give
the monotonicity and perturbation estimates. For $p\in L$ the flow
of \eqref{eq:dilation} preserves $\Erho$ and commutes with $\sigma$.
Thus the conjugation argument of Proposition~\ref{prop:eh-facts}
applies to $x\mapsto ax+p$. Comparing the quadratic parts at infinity
with centers in $L$ and a $\rho$-invariant radial cutoff proves
the transformation laws.

For $p\in L\cap\interior C$ and small $a>0$, the same lower bound
for $\Phi_H$ on $p+a\Srho$ proves positivity.

Set $N=\lfloor b/\pi\rfloor$. For $a>\sup_z\bigl|H(z)-b|z|^2\bigr|$,
the two Fourier estimates proving \eqref{eq:slope-index} restrict
to $\Erho$. Use \eqref{r:eq:compact-linking} for the lower bound
and normalized projection onto $V_N\cap\Erho$ for the upper bound.
This gives
\[
 \EHrho\{\Phi_H<a\}=\FRrho(\Srho\cap V_N)
 =\begin{cases}
 n,&N=1,\\
 \infty,&N\geqslant2.
 \end{cases}
\]
Indeed the first mode consists of $n$ sign lines, and the second
is fixed by \eqref{r:eq:rc-halfshift}.

Since $\Phi_H$ is invariant under the isometry $\mathcal{R}$,
its gradient at a fixed point is fixed. Hence
\[
 \nabla(\Phi_H|_{\Erho})(x)=\nabla\Phi_H(x)\in\Erho
 \qquad(x\in\Erho).
\]
Consequently the compactness argument for \eqref{eq:gradient}
applies on $\Erho$, and restricted critical points are smooth
one-periodic brake orbits. At a positive value noncritical on
$\Erho$, choose the band and the gradient bound on $\Erho$ itself.
For each $\Theta\in\Gammarho$ choose the norm cutoff in
\eqref{eq:ascent} using $\sup_{v\in\Srho}\|\Theta(v)\|_E$.
The field commutes with $\sigma$ and the same variation of constants
formula gives time maps in $\Gammarho$. By \eqref{r:eq:open-slice-real}
the pseudoindices on the two sides of the band agree, proving
spectrality.
\end{proof}

\subsection{Comparison and choice of center}\label{r:sec:comparison}

\begin{proof}[Proof of Theorem~\ref{r:thm:main}]
Suppose first that $C$ is centered, smooth and positively curved.
For $b>s_k(C,\rho)$, Lemma~\ref{lem:compact-detection} gives a compact
invariant set $K\subset\{u\in\Lambda_\rho:\Psi_C(u)<b\}$ of index
at least $k$. With $V=\Pi K$ and
\mbox{$\mathcal{W}=\{rv:r>0,\ v\in V\}$}, \eqref{eq:cone-energy-bound}
and \eqref{r:eq:compact-linking} give \eqref{eq:upper-linking}
on $\Erho^-+L+\mathcal{W}$ with pseudoindex $\EHrho$.
The Hamiltonian \eqref{eq:majorant} is $\rho$-invariant, so
$\cEH_k(C,\rho)\leqslant b\kappa$. Letting $\delta\downarrow0$
and $b\downarrow s_k(C,\rho)$ proves the upper bound.

For the lower bound we first check that the convex reduction
restricts to brake loops. If $v\in\Erho^+$, the minimization
\eqref{eq:reduced-K} is invariant under $\mathcal{R}$. Uniqueness
implies
\[
 x_\tau(v)\in\Erho,\qquad W_\tau(v)\in H^1\cap(\Erho^-\oplus L).
\]
Since $\nabla h$ commutes with $\rho$, the map $p(v)$ in
\eqref{eq:positive-dual-map} satisfies $p(v)(-t)=\rho p(v)(t)$.
It has mean zero by \eqref{eq:negative-euler}, so $Jp(v)\in V_\rho$
by $J\rho=-\rho J$. Conversely, for $u\in V_\rho$ we have $P^+\Pi u\in\Erho^+$.
Thus the maps \eqref{eq:normalized-maps} restrict to
$\sigma$-equivariant maps in both directions, giving
\begin{equation}\label{r:eq:negative-sublevel}
 \FRrho\{v\in\Srho:f_\tau(v)<0\}
 =\FRrho\{u\in\Lambda_\rho:\Psi_C(u)<\tau\}.
\end{equation}

The flows of \eqref{eq:dilation} with $p=0$ and
\eqref{eq:graph-vector-field} preserve $\Erho$ in both time
directions and commute with $\sigma$. Thus the deformation in
Proposition~\ref{prop:graph-pseudoindex-bound} restricts to a
member of $\Gammarho$. For $H\in\mathcal{F}_\rho(C)$, $0<\tau<\tau'$
and $a>0$, \eqref{eq:graph-tail-error} on $\Erho$ implies the inclusion
in \eqref{eq:graph-pseudoindex-bound} on $\Srho$. By
\eqref{r:eq:open-slice-real} and \eqref{r:eq:negative-sublevel},
\begin{equation}\label{r:eq:graph-pseudoindex-bound}
 \EHrho\{\Phi_H<a\}\leqslant
 \FRrho\{u\in\Lambda_\rho:\Psi_C(u)<\tau'\}.
\end{equation}

Now fix $H\in\mathcal{F}_\rho(C)$ and choose
$0<c<a<\tau<\tau'<s_k(C,\rho)$ with $c\notin\mathcal{S}(C)$.
Apply Lemma~\ref{lem:comparison-family} with $B=B_0$ from
\eqref{eq:graph-tail-error}, $\zeta=1$, $b>2\pi$ and $\delta$
small enough to exclude action $c$. The family is $\rho$-invariant.
By \eqref{r:eq:graph-pseudoindex-bound} we obtain the real
version of \eqref{eq:initial-bound}, hence
$\cEH_k(\widehat{H}_\tau,\rho)\geqslant a>c$.
By Proposition~\ref{r:prop:ham-properties} the selector is finite,
continuous along the family and attained by a brake orbit.
It cannot cross $c$, so Hamiltonian monotonicity gives
$\cEH_k(H,\rho)\geqslant\cEH_k(\widehat{H}_M,\rho)>c$.
Take the infimum over $H$ and let $c\uparrow s_k(C,\rho)$
as in Proposition~\ref{thm:smooth}.

For an arbitrary centered $C$, both values are positive and finite
by comparison with balls. The approximants in
Lemma~\ref{lem:convex-approximation} are $\rho$-invariant in adapted
coordinates. By \eqref{eq:selector-sandwich} both selectors converge
to their values on $C$, so they agree there. For $p\in L\cap\interior C$,
translation invariance now gives
\[
 s_k(C-p,\rho)=\cEH_k(C-p,\rho)=\cEH_k(C,\rho).
\]
Finally $Sp$ is fixed by $S\rho S^{-1}$ for linear symplectic $S$.
Applying \eqref{r:eq:covariance} to $C-p$ gives symplectic covariance
and, on comparing two choices of $A$ in \eqref{r:eq:rc-normal-form},
independence of adapted coordinates.
\end{proof}

\section{Brake characteristics and their actions}\label{r:sec:dual-spectrality}

\subsection{The action of a generalized characteristic}

In adapted coordinates, \eqref{r:eq:brake-characteristic} says that
$y$ is a brake loop with $-J\dot{y}(t)\in N_C(y(t))$ a.e., where
\[
 N_C(y)=\{p\in\R^{2n}:\ip{p}{z-y}\leqslant0\ \text{for all }z\in C\}.
\]
Translation by a vector in $L$ preserves the brake condition
and the full action since $\int_0^1\dot{y}=0$.

For centered $C$ put $h=h_C$. Its convex subdifferential on $\partial C$ is
\begin{equation}\label{r:eq:normal}
 \partial h(y)=\{p\in N_C(y):\ip{p}{y}=2\}.
\end{equation}
Indeed a subgradient is normal and differentiation along the ray
gives the pairing. Conversely $\ip{p}{y}=\sigma_C(p)=2$
gives $h(y)+h^*(p)=\ip{p}{y}$ by \eqref{eq:support}.

\begin{lemma}\label{r:lem:normalized-characteristic}
Every generalized brake closed characteristic of action $T$
has $T>0$ and admits a Lipschitz parametrization with
\begin{equation}\label{r:eq:rc-generalized-brake}
 y(-t)=\rho y(t),\qquad
 \dot{y}(t)=TJp(t),\qquad p(t)\in\partial h(y(t))\quad\text{a.e.}
\end{equation}
In particular $\beta_\rho(C)\leqslant T$.
\end{lemma}
\begin{proof}
Take $B^{2n}(r)\subset C$ with $r>0$. For the given parametrization $x$,
the action density is even by brake symmetry, and normality gives
\[
 a(t)=\lambda_0(x(t))[\dot{x}(t)]
     =\frac{1}{2}\sigma_C(-J\dot{x}(t))\geqslant \frac{r}{2}|\dot{x}(t)|.
\]
Thus $T=\int_0^1a(t)\,dt>0$. The function
$s(t)=T^{-1}\int_0^t a(\tau)\,d\tau$ is odd and nondecreasing
with $s(t+1)=s(t)+1$. Integrating the bound on $|\dot{x}|$ gives
\[
 |x(t)-x(t')|\leqslant(2T/r)|s(t)-s(t')|.
\]
Thus $x=y\circ s$ for a Lipschitz brake loop $y$, even when
$x$ has intervals of rest. Since $s'=a/T$, the map $s$ pushes
$a(t)\,dt/T$ forward to Lebesgue measure. Thus $y$ is differentiable
at $s(t)$ for almost every $t$ with $a(t)>0$.
The chain rule and \eqref{r:eq:normal} give
\[
 -J\dot{y}(s(t))/T=-J\dot{x}(t)/a(t)\in\partial h(x(t)),
\]
which proves \eqref{r:eq:rc-generalized-brake} for almost every
new time.

Now $\ip{p}{y}=2$ and $h^*(p)=1$, so
\[
 \A(\dot{y})=\int_y\lambda_0=T,\qquad
 \HH_C(\dot{y})=T^2.
\]
Use $\dot{y}/\sqrt{T}$ in \eqref{r:eq:rc-beta}.
\end{proof}

\subsection{Smooth positively curved bodies}

\begin{proposition}\label{r:prop:dual-spectrality}
If $C$ is centered, smooth and positively curved, every $s_k(C,\rho)$
is the full action of a brake closed characteristic on $\partial C$
and a critical value of $\HH_C$ on $\{u\in V_\rho:\A(u)=1\}$.
\end{proposition}
\begin{proof}
Put $T=s_k(C,\rho)$ and fix $\tau>T$. By Theorem~\ref{r:thm:main}
there are $H_j\in\mathcal{F}_\rho(C)$ with
$\cEH_k(H_j,\rho)<\tau$ and $\cEH_k(H_j,\rho)\to T$.
Apply Lemma~\ref{lem:comparison-family} to each $H_j$ with
$B=\zeta=1$, choosing $\delta_j\downarrow0$ sufficiently small
and then $b_j>2\pi$ sufficiently large outside $\pi\N$.
The last member $K_j$ of the $j$th family belongs to
$\mathcal{F}_\rho(C)$ and dominates $H_j$. By
\eqref{r:eq:eh-definition} and Hamiltonian monotonicity,
\[
 T\leqslant d_j:=\cEH_k(K_j,\rho)\leqslant\cEH_k(H_j,\rho)<\tau.
\]
By Proposition~\ref{r:prop:ham-properties}, $d_j$ is attained by a
one-periodic brake orbit. The rescaling in \eqref{eq:small-action}
preserves its brake symmetry and gives a loop $y_j$ on $\partial C$
with
\[
 y_j(t)=\phi^{P_jt}(y_j(0)),\qquad
 \frac{d_j}{1+2\delta_j}\leqslant P_j\leqslant\frac{d_j}{1+\delta_j}.
\]
Thus $P_j\to T$. By compactness, $y_j(0)\to z\in\partial C\cap L$
along a subsequence. Continuity of the flow gives uniform convergence
on $[0,1]$ to $y(t)=\phi^{Tt}(z)$. Hence $y$ is a one-periodic brake
loop with $\int_y\lambda_0=T$.

Put $u=\dot{y}/\sqrt{T}$. Then $\A(u)=1$ and
$-Ju=\sqrt{T}\nabla h(y)$. Fenchel equality gives
$\nabla h^*(-Ju)=\sqrt{T}y$ and $\HH_C(u)=T$. The Lipschitz bound
\eqref{eq:inverse-bounds} justifies differentiation under the
integral. Since $\Pi u=(y-\int_0^1y)/\sqrt{T}$ and $J\Pi$ is
self-adjoint, for $v\in V_\rho$ we obtain
\[
 d\HH_C(u)[v]=\sqrt{T}\ip{Jy}{v}_{L^2}
 =T\ip{J\Pi u}{v}_{L^2}=T\,d\A(u)[v].
\]
Since $d\A(u)[u]=2$, this proves constrained criticality.
\end{proof}

\subsection{Passage to an arbitrary convex boundary}

\begin{proof}[Proof of Theorem~\ref{r:thm:plateau}]
For any $z_0\in L\cap\interior C$, Theorem~\ref{r:thm:main} gives
$s_k(C,\rho)=s_k(C-z_0,\rho)$. Translating by $-z_0$ also preserves
brake characteristics and their actions. Linear symplectic changes
of coordinates preserve $\omega_0$ and $\lambda_0$, so we may take
$C$ centered and work in adapted coordinates.

Take smooth positively curved invariant approximants $C_j$ from
Lemma~\ref{lem:convex-approximation}, with
$(1-\varepsilon_j)C\subset C_j\subset C$ and $\varepsilon_j\downarrow0$.
For fixed $k$, \eqref{eq:selector-sandwich} gives
$T_j=s_k(C_j,\rho)\to s_k(C,\rho)=T>0$.
By Proposition~\ref{r:prop:dual-spectrality}, take brake loops
\[
 y_j:S^1\longrightarrow\partial C_j,\qquad
 \dot{y}_j=T_jJp_j,\qquad p_j=\nabla h_{C_j}(y_j).
\]
Choose $r,R>0$ with $B^{2n}(r)\subset C_j\subset B^{2n}(R)$
for all $j$. Then
\[
 2=\ip{p_j}{y_j}=\sigma_{C_j}(p_j)\geqslant r|p_j|.
\]
Hence $(y_j)$ is bounded and equi-Lipschitz. Arzel\`a--Ascoli
and weak-$*$ compactness with separable predual $L^1$ give a
subsequence with
\[
 y_j\to y\text{ uniformly},\qquad p_j\rightharpoonup^*p\text{ in }L^\infty.
\]
The bounds $h_C\leqslant h_{C_j}\leqslant(1-\varepsilon_j)^{-2}h_C$
give locally uniform convergence, hence $h_C(y)=1$. The limit
retains the brake symmetry. Passing to the limit in the integral
equation yields $\dot{y}=TJp$ almost everywhere. For $z\in\R^{2n}$,
\[
 h_{C_j}(z)\geqslant1+\ip{p_j(t)}{z-y_j(t)}.
\]
For each nonnegative $\varphi\in L^1(S^1,\R)$, uniform convergence
gives $\varphi\,(z-y_j)\to\varphi\,(z-y)$ in $L^1$. Integrating
against $\varphi$ and using weak-$*$ convergence therefore yields
$h_C(z)\geqslant1+\ip{p(t)}{z-y(t)}$ almost everywhere.
Taking $z$ first in a countable dense set and then using continuity
gives $p(t)\in\partial h_C(y(t))$ almost everywhere. By \eqref{r:eq:normal},
\[
 \int_y\lambda_0=\frac{T}{2}\int_0^1\ip{y}{p}\,dt=T>0.
\]
After translation to any other fixed interior center,
Lemma~\ref{r:lem:normalized-characteristic} gives the parametrization
\eqref{r:eq:rc-generalized-brake} of the same characteristic.
If $\partial C$ is smooth, radial transversality makes the squared
gauge smooth off zero, so the inclusion gives the classical equation
$\dot{y}=TJ\nabla h_C(y)$ in centered coordinates.
For $k=1$, the lower bound in the lemma proves minimality.

The bounds \eqref{r:eq:plateau-bounds} follow from
Proposition~\ref{r:prop:dual-terminal}. In particular the double
traversal of a least-action brake characteristic realizes every
selector with $k>n$. Proposition~\ref{r:prop:real-ellipsoid} gives
\eqref{r:eq:ellipsoid-intro}. For $B^{2n}(R)$ with $\rho_0$,
all $a_j=\pi R^2$, so
\[
 s_n(B^{2n}(R),\rho_0)=\pi R^2,\qquad
 s_{n+1}(B^{2n}(R),\rho_0)=2\pi R^2.
\]
This proves sharpness.
\end{proof}

\subsection{Planar convex bodies}

\begin{corollary}\label{r:cor:planar}
For a $\rho$-invariant convex body $C\subset\R^2$ the real sequence is
\[
 \operatorname{area}(C),\quad 2\operatorname{area}(C),\quad
 2\operatorname{area}(C),\ldots.
\]
\end{corollary}
\begin{proof}
Translation and linear symplectic maps preserve area. Take
$0\in\interior C$ and $\rho=\rho_0$. Write
\[
 z(\theta)=R(\theta)e^{i\theta},\qquad R(\theta)=1/j_C(e^{i\theta}).
\]
Here $R$ is positive, even and Lipschitz. Wherever $z$ is
differentiable, every supporting normal annihilates $z'(\theta)$
and $\ip{-Jz'(\theta)}{z(\theta)}=R(\theta)^2>0$. Thus $-Jz'(\theta)$
is outward. The loop $t\mapsto z(2\pi t)$ is a generalized brake
closed characteristic of winding number one.

Every generalized brake closed characteristic $y$ admits an
absolutely continuous angle lift on $[0,1]$ with
\[
 \dot{\theta}=\frac{\ip{-J\dot{y}}{y}}{|y|^2}\geqslant0.
\]
Its positive action forces the winding number $m$ to be positive.
The change of variables from $t$ to $\theta$ gives
\[
 \int_y\lambda_0
 =\frac{1}{2}\int_{\theta(0)}^{\theta(0)+2\pi m}R(\theta)^2\,d\theta
 =m\operatorname{area}(C).
\]
The least action is the area, so \eqref{r:eq:plateau-bounds} gives the claim.
\end{proof}

The triangle $C$ with vertices $(2,0),(-1,1),(-1,-1)$ illustrates
the distinction between $\ker D$ and $\Fix(\sigma)$ in
\eqref{r:eq:cut-minimum}. Let $y$ traverse its sides in this order,
starting at $(2,0)$ and moving linearly on each third of the period.
Then $y(-t)=\rho_0 y(t)$ and
$\sigma_C(-J\dot{y})=\ip{-J\dot{y}}{y}=6$ on each open side.
Thus $\HH_C(\dot{y})=9$ by \eqref{eq:support}, and
Corollary~\ref{r:cor:planar} gives $\beta_{\rho_0}(C)=3$.

Now traverse the same triangle in half a period and rest for the
other half. On one period put
\[
 x(t)=
 \begin{cases}
 y(2t+1/2),&-1/4\leqslant t\leqslant1/4,\\
 y(0),&1/4\leqslant t\leqslant3/4.
 \end{cases}
\]
The periodic extension is a brake loop with $D(\dot{x})=0$ and
$\sigma\dot{x}\ne\dot{x}$. Since $\A(\dot{x})=3$ and
$\HH_C(\dot{x})=2\HH_C(\dot{y})=18$, the normalized velocity
attains the minimum $2\beta_{\rho_0}(C)$ on $\Lambda_{\rho_0}\cap\ker D$.

\end{document}